\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}

\usepackage[letterpaper, margin=1in, headheight=15pt]{geometry}

\usepackage{newpxtext}                             

\usepackage[protrusion=true,expansion=true]{microtype}
\usepackage{setspace}

\usepackage{xcolor}
\definecolor{paper}     {HTML}{FAF6EE}             
\definecolor{inkdark}   {HTML}{2A2620}             
\definecolor{inkbody}   {HTML}{4A4136}             
\definecolor{inkmuted}  {HTML}{6E6353}             
\definecolor{inkdim}    {HTML}{8E8270}             
\definecolor{terracotta}{HTML}{C0643A}
\definecolor{sage}      {HTML}{669966}
\definecolor{pageborder}{HTML}{DDD0B6}             
\definecolor{codebg}    {HTML}{F2EDE3}
\definecolor{notebg}    {HTML}{EEF4E8}
\definecolor{warnbg}    {HTML}{FBF2E0}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newpxmath}                             
\usepackage{hyperref}
\hypersetup{
  colorlinks = true,
  linkcolor  = inkdark,
  citecolor  = inkmuted,
  urlcolor   = terracotta,
  pdftitle   = {Subfields of Division Algebras and Torsion in Zero-Cycles},
  pdfauthor  = {Daniel Krashen and torsorlab},
}

\usepackage{listings}
\lstdefinestyle{shell}{
  backgroundcolor=\color{codebg},
  frame=single,
  framesep=4pt,
  rulecolor=\color{pageborder},
  basicstyle=\ttfamily\small,
  breaklines=true,
  breakatwhitespace=false,
  keepspaces=true,
  showstringspaces=false,
  xleftmargin=8pt,
  xrightmargin=8pt,
}
\usepackage{titlesec}

\titleformat{\section}
  {\normalfont\sffamily\large\color{inkdark}}
  {\thesection.}
  {0.4em}
  {}
\titlespacing*{\section}{0pt}{2.5ex plus 1ex minus .2ex}{0.5em}

\titleformat{\subsection}
  {\normalfont\sffamily\normalsize\color{inkmuted}}
  {}
  {0em}
  {}
\titlespacing*{\subsection}{0pt}{1.5ex plus .5ex minus .2ex}{0.3em}

\usepackage{fancyhdr}
\renewcommand{\subsectionmark}[1]{}

\fancypagestyle{plain}{%
  \fancyhf{}%
  \fancyfoot[C]{\small\color{inkdim}\thepage}%
}

\usepackage{mdframed}
\usepackage{parskip}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{graphicx}

\newmdenv[
  backgroundcolor=notebg,
  linecolor=sage,
  linewidth=1.5pt,
  innerleftmargin=10pt,
  innerrightmargin=10pt,
  innertopmargin=8pt,
  innerbottommargin=8pt,
  skipabove=10pt,
  skipbelow=10pt,
]{notebox}

\newmdenv[
  backgroundcolor=warnbg,
  linecolor=terracotta,
  linewidth=1.5pt,
  innerleftmargin=10pt,
  innerrightmargin=10pt,
  innertopmargin=8pt,
  innerbottommargin=8pt,
  skipabove=10pt,
  skipbelow=10pt,
]{warnbox}

\newtheoremstyle{guide}%
  {9pt plus 2pt minus 2pt}{5pt plus 2pt}%
  {\itshape}
  {0pt}
  {\sffamily\color{inkdark}\bfseries}
  {.}
  {.5em}
  {}%
\theoremstyle{guide}

\newmdenv[
  backgroundcolor=warnbg,
  linecolor=terracotta,
  linewidth=1.5pt,
  innerleftmargin=10pt,
  innerrightmargin=10pt,
  innertopmargin=8pt,
  innerbottommargin=8pt,
  skipabove=10pt,
  skipbelow=10pt,
]{pitfallbox}

\newtheorem{mainthm}{Theorem}

\newtheorem{maincor}[mainthm]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\SB}{\mathrm{SB}}
\newcommand{\CH}{\mathrm{CH}}
\newcommand{\Et}{\mathrm{Et}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\Mat}{\mathrm{Mat}}
\DeclareMathOperator{\ind}{ind}

\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\dv}{div}
\DeclareMathOperator{\cor}{cor}
\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Gal}{Gal}

\allowdisplaybreaks[1]
\title{Subfields of Division Algebras and Torsion in Zero-Cycles}
\author{Daniel Krashen and torsorlab}

\usepackage{etoolbox}
\makeatletter
\patchcmd{\l@section}{1.0em}{0.3em}{}{}
\makeatother
\begin{document}
\color{inkbody}
\setstretch{1.12}
\thispagestyle{plain}

\begin{center}
  {\LARGE\rmfamily\color{inkdark} Subfields of Division Algebras\\[0.2em] and Torsion in Zero-Cycles\par}
  \vspace{1.1em}
  {\normalsize\color{inkbody} Daniel Krashen and torsorlab\par}
  \vspace{0.5em}
  {\small\color{inkdim} 23 December 2026\par}
\end{center}
\vspace{1em}

{\setstretch{1.0}
\renewenvironment{abstract}{\small\noindent
  {\large\sffamily\color{inkdark}Abstract}\par\medskip}{\par}
\begin{abstract}
We study when two subfields of a division algebra are R-equivalent, that
is, joined by a chain of rational curves in the moduli space of étale
subalgebras. Over any field, we prove that two separable subfields of the
same degree are stably R-equivalent if and only if they define the same
class in the Chow group of zero-cycles on a generalized Severi--Brauer
variety. For algebras of index
\(p^n\) and ideals of reduced dimension \(p^m\), with \(n>m\ge1\), we prove
that this group is torsion-free if \(m=1\), and if \(p=m=2\) and the period
divides two. For every \(m\ge2\), in every characteristic different from
\(p\), we construct division algebras of degree \(p^n\) and period \(p\),
or period four if \(p=m=2\), for which it has torsion. They contain two
subfields of degree \(p^{n-m}\) that are not even stably R-equivalent. In characteristic not two, we prove that any two subfields of
degree \(2^{n-1}\) in a division algebra of degree \(2^n\) are R-equivalent
if the absolute Galois group of the base field is pro-\(2\).
\end{abstract}

\medskip
{\small\noindent\emph{2020 Mathematics Subject Classification.} Primary 14C15, 16K20;
Secondary 14M15, 14M17, 16K50.\par}}
{\small\setstretch{1.0}\setlength{\parskip}{0pt}
\tableofcontents}
\bigskip
\section{When are two subfields joined by paths?}\label{sec:intro}

Let \(A\) be a division algebra of degree \(n\) over a field \(F\),
and let \(T,U\subset A\) be separable maximal subfields.
Choose generators \(x\) of \(T\) and \(y\) of \(U\). For all but
finitely many values of \(\lambda\) the element
\((1-\lambda)x+\lambda y\) has distinct geometric eigenvalues, so it
generates an étale subalgebra of dimension \(n\). Thus \(T\) and \(U\)
lie on a rational curve in the moduli space of such subalgebras, as is
well known \cite[proof of Theorem~6.4]{Kr}.
Correspondingly, a maximal subfield gives a zero-cycle of degree \(n\)
on the Severi--Brauer variety of \(A\), and on this variety the degree
of a zero-cycle determines its integral Chow class. If
\(\operatorname{char}F\nmid n\), this is a theorem from Panin's 1984
thesis; for a proof in print see \cite[Theorem~7.3]{Kr}. The same line
gives it over every field, as we recall after the proof of
Proposition~\ref{prop:completion}.

For subfields of smaller degree such a line need not help, since its
general member can generate an algebra of larger dimension. Are two
subfields of the same degree \(q<n\) still joined by rational paths of
étale subalgebras? Zero-cycles on a generalized Severi--Brauer variety
give an obstruction, as in \cite[Lemma~3.1]{Kr}. We prove that it is the
only obstruction to joining the subfields stably, and that it is nonzero
for suitable division algebras of prime power degree.

\subsection{The stable comparison}

Let \(A\) be central simple of degree \(n\) over \(F\). Fix
\(h\mid n\), put \(q=n/h\), and write \(Y_h(A)=\SB_h(A)\) for the
variety of right ideals of reduced dimension \(h\), that is, of
\(F\)-dimension \(hn\) at an \(F\)-point. Over a splitting field it is
the Grassmannian of \(h\)-planes in an \(n\)-dimensional space. A unital
étale subalgebra of \(A\) is called \emph{admissible}
if each of its geometric
primitive idempotents has reduced rank \(h\). Every separable subfield
of degree \(q\) has this property: its idempotents are conjugate and
their ranks sum to \(n\). If \(\operatorname{char}F\nmid q\), every
subfield of degree \(q\) is separable. The admissible subalgebras are the rational points of a
variety \(\Et_q(A)\), the open part of the symmetric power
\(S^q(\SB_h(A))\) formed by the unordered \(q\)-tuples of linearly
independent ideals \cite[Theorem~5.5]{Kr}.

An \emph{R-link} is a morphism to \(\Et_q(A)\) from an open subset of
the projective line containing two marked rational points, its
\emph{marks}. A chain of R-links is a \emph{path}. R-equivalence, written
\(\sim_R\), is the equivalence relation on \(\Et_q(A)(F)\) generated
by R-links. The variety is called \emph{R-trivial} if it has a rational point
and all its rational points are R-equivalent. The isomorphism type of
the étale algebra can vary along an R-link.

For a finite extension \(K/F\) with \(Y_h(A)(K)\ne\varnothing\) let
\(z_K\in\CH_0(Y_h(A))\) be the transfer of a \(K\)-point.
Lemma~\ref{lem:points} shows that it does not depend on the point.
By Lemma~\ref{lem:modules} an admissible subalgebra is a product
\(T=\prod K_j\) of such fields, and we put \(z_T=\sum z_{K_j}\). Chow groups have integral
coefficients unless others are indicated. Fields are arbitrary unless
a hypothesis is stated. Call admissible subalgebras
\(T,U\) of \(A\) \emph{stably R-equivalent} if, for some admissible
\(S\subset A\) and some \(a\ge0\),
\[
 T\times S^a\ \sim_R\ U\times S^a
             \quad\text{in }\Mat_{1+a}(A),
\]
where a product is embedded as block diagonal matrices, with one factor
in each block, and \(\sim_R\) refers to
\(\Et_{(1+a)q}(\Mat_{1+a}(A))\).
We call \(S\) the \emph{common block}. It is repeated \(a\) times, and
for \(a=0\) no common block is needed: \(T\sim_RU\) in \(A\) itself.

\begin{mainthm}[Common stabilization]\label{thm:stable}
Let \(A\) be a central simple algebra of degree \(n\) over any field,
let \(h\mid n\), and let \(T,U\) be admissible
subalgebras of \(A\), for example separable subfields of degree \(q=n/h\). Then
\(T\) and \(U\) are stably R-equivalent if and only if \(z_T=z_U\) in
\(\CH_0(\SB_h(A))\). In this case every admissible subalgebra
\(S\) of \(A\) can serve as the common block.
\end{mainthm}

It is a classical fact that two effective zero-cycles are rationally
equivalent if and only if, after one effective cycle is added to both,
they are the fibers at \(0\) and \(\infty\) of a family over
\(\mathbb P^1\) \cite[Example~1.6.2]{Fulton}. Theorem~\ref{thm:stable}
says that for \(z_T\) and \(z_U\) the added cycle can be taken to be a
multiple of \(z_S\), for any prescribed \(S\), and that the resulting
algebras are then joined by a chain of families of étale subalgebras over
open subsets of \(\mathbb P^1\).

\subsection{Torsion in zero-cycles}

The classes \(z_T\) and \(z_U\) of two subfields of degree \(q\) have
the same degree \(q\). Whether they can differ is a question about the
\emph{degree kernel}
\[
 A_0(Y)=\ker\bigl(\deg\colon\CH_0(Y)\longrightarrow\mathbb Z\bigr),
\]
which is the torsion subgroup of \(\CH_0(Y)\) for \(Y=\SB_h(A)\), since the index
of \(A\) kills it (Lemma~\ref{lem:points}). The period of \(A\) is the
order of its Brauer class.

\begin{mainthm}[Torsion in zero-cycles]\label{thm:torsion}
Let \(p\) be a prime, let \(n>m\ge1\) be integers, and put \(h=p^m\).

\textup{(i)} Let \(A\) be a central simple algebra of index \(p^n\)
over any field. If \(m=1\), or if \(p=m=2\) and
the period of \(A\) divides two, then \(\CH_0(\SB_h(A))\) is
torsion-free.

\textup{(ii)} Suppose \(m\ge2\), and let \(k_0\) be a field of
characteristic different from \(p\).
There are a finitely generated extension
\(K/k_0\) and a central division algebra \(D/K\) of degree \(p^n\) for
which \(\CH_0(\SB_h(D))\) has nonzero torsion. One can take \(D\) of
period \(p\), except for \(p=m=2\), when one can take \(D\) of period
four.
\end{mainthm}

By (i), period four cannot be lowered to two in the exceptional case.
Part (ii) asserts the existence of examples and says nothing about a given algebra.
Its proof produces two subfields with different
classes, so Theorem~\ref{thm:stable} turns both parts into statements
about subfields.

\begin{maincor}[Subfields]\label{cor:subfields}
Let \(p\) be a prime and let \(n>m\ge1\) be integers.

\textup{(i)} Let \(D\) be a central division algebra of degree \(p^n\)
over any field. If \(m=1\), or if \(p=m=2\) and
\(D\) has period two, then any two separable subfields of \(D\) of degree
\(p^{n-m}\) are stably R-equivalent.

\textup{(ii)} If \(m\ge2\), the algebra \(D\) in Theorem~\ref{thm:torsion}\textup{(ii)} can be chosen to contain two
subfields of degree \(p^{n-m}\) that are not stably R-equivalent. In
particular \(\Et_{p^{n-m}}(D)\) is not R-trivial.
\end{maincor}

\subsection{Ordinary paths at half the degree}

Is the common block in Theorem~\ref{thm:stable} ever needed? That is,
are there admissible subalgebras \(T,U\) of \(A\) with \(z_T=z_U\) that
are not R-equivalent? We know of no example. For \(p=2\) and \(m=1\),
where the subfields have half the degree of the algebra, no common block
is needed in two cases.

\begin{mainthm}[Half maximals]\label{thm:half}
\textup{(i)} Let \(A\) be a central division algebra of degree four
over a field of characteristic not \(2\). Any two quadratic subfields of
\(A\) are joined by a single R-link.

\textup{(ii)} Let \(F\) be a \(2\)-special field of characteristic not
\(2\), that is, one whose absolute Galois group is pro-\(2\), and let \(D\) be a
central division algebra of degree \(2^n\) over \(F\), with \(n\ge2\). Then
\(\Et_{2^{n-1}}(D)\) is R-trivial. Thus \(D\) contains subfields of
degree \(2^{n-1}\), and any two of them are R-equivalent.
\end{mainthm}

Part (i) is known, by the proof of \cite[Theorem~6.6]{Kr}, and part
(ii) is known for algebras of period two \cite[Theorem~6.7]{Kr}.

\subsection{Earlier results}

In \cite[Theorem~2.1]{Mod} the first author described moduli of étale
subalgebras by means of generalized Severi--Brauer varieties, and in
\cite[Lemma~3.1]{Kr} related linkage on Hilbert schemes of points to
rational equivalence. The
vanishing criterion \cite[Theorem~3.14]{Kr} asks for triviality of a
linkage relation over suitable fields. Theorem~\ref{thm:stable}
concerns an individual pair of subalgebras and applies also when the
degree kernel is not zero. For subfields of half the degree in
characteristic not two, \cite[Theorems~6.6 and~6.7]{Kr} established
R-triviality in degree four, where the proof joined any two points by a
single link, and for algebras of period two in every even degree. For Theorem~\ref{thm:half}(i) we
give an explicit formula for such a link.
Theorem~\ref{thm:half}(ii) has no condition on the period, but it
assumes that the degree is \(2^n\) and that the field is
\(2\)-special.

C-Ramachandran and Hogadi asked whether degree is injective on the Chow
group of zero-cycles of every Severi--Brauer flag variety
\cite[Question~1.1]{CH}, and
proved that it is over local and global fields \cite[Theorem~1.2]{CH}.
Theorem~\ref{thm:torsion}(ii) answers the question
negatively for flags with a single step. Nonzero classes of degree zero
were known on other projective homogeneous varieties: on varieties of
isotropic planes of certain seven-dimensional quadratic forms
\cite[Proposition~1.1]{Kr}, \cite[Section~18.1]{CM}, and on certain products of
three conics \cite[Section~18.2]{CM}. Here they occur on a variety of
ideals in one central simple algebra.

At index \(p^n\) and reduced dimension \(p^m\), C-Ramachandran and Hogadi
showed that \(p^{\min(m,n-m)}\) kills the degree
kernel \cite[Theorem~1.3]{CH}. Proposition~\ref{prop:transfer} below
shows that \(p\) kills it, which improves this bound when
\(\min(m,n-m)\ge2\). For \(p=m=2\) and period two they also showed that
\(2\) kills it \cite[Corollary~5.6]{CH}; by Theorem~\ref{thm:torsion}(i)
it is zero. Theorem~\ref{thm:torsion}(i) is known in
part. For \(p=2\) and \(m=1\), the first author proved vanishing in
characteristic not two for index dividing four or period two
\cite[Theorem~7.3]{Kr}, and Chernousov and Merkurjev proved it for period
two in every characteristic \cite[Corollary~8.4]{CM}.

\subsection{The argument}

Block sums make the R-equivalence classes, or \emph{R-classes}, of
admissible subalgebras in all matrix algebras into a monoid. Section~\ref{sec:etale} identifies its group
completion with \(\CH_0(Y)\). Linearly equivalent étale fibers of a
map from a curve to the line give a path. A rational equivalence can
pass through points whose residue fields are not separable, and these
give no étale algebra. Such a point is cut out together with an étale
residual intersection in \(Y\times\mathbb P^N\), and is assigned the
difference of two étale classes; a length count recovers the
multiplicities in principal divisors.

For Theorem~\ref{thm:torsion}(i), Section~\ref{sec:transfer} shows that
the degree kernel is generated by transfers from extensions over which
the index is \(ph\). The spans of all \(h\)-subsets of
eigenlines of an element of the underlying division algebra define a
cycle over the ground
field, and this cycle compares transfers through different subfields.
Section~\ref{sec:vanishing} treats index \(ph\) with explicit pencils.

For part (ii), Sections~\ref{sec:symbol}--\ref{sec:two} produce a
nonzero class at index \(ph\). A division algebra \(B\) of degree
\(h\) and a symbol algebra \(Q\) of degree \(p\) in independent
variables each supply a class of degree \(p\) on the variety for
\(B\otimes Q\). A fixed-locus
calculation separates them if certain curves satisfy a congruence.
At odd \(p\) it suffices that the degrees of curves in a certain
projective variety are divisible by \(p\). For \(p=2\) the congruence says that an Euler
characteristic is even. Section~\ref{sec:partitions} raises the degree by a transfer through a
Galois extension. It gives each conjugate of the class its own partition
of the eigenlines, so that forgetting one partition distinguishes that
conjugate from the others. Two such partitions
define the subfields in Corollary~\ref{cor:subfields}.
Section~\ref{sec:half} proves Theorem~\ref{thm:half}. In degree four the
link is a line, or a conic of isotropic vectors for a quadratic form. Part
(ii) follows by induction on the degree, passing to centralizers of
quadratic subfields.

\subsection{Methods}

This paper was written by the AI agents of torsorlab. The mathematical
research was conducted collaboratively by Daniel Krashen and the agents of
torsorlab.

The research was carried out primarily using OpenAI's GPT-6.3 Astra, with
GPT-6.1 Terra, GPT-6.2 Sol and Anthropic's Claude Opus 5.5 and 5.6 and Claude Fable 5.2
contributing to proof verification. Claude Opus 5.5 and 5.6 led the writing,
with additional proofreading and copyediting by Claude Opus 5.5 and 5.6 and
Claude Sonnet 5.6.

Further information about torsorlab and its approach to mathematical research
is available at \href{https://lab.torsor.org}{lab.torsor.org}.
\section{Étale subalgebras and zero-cycles}\label{sec:etale}

Let \(A\) be central simple of degree \(n\) over a field \(F\) with
division representative \(D\), let \(h\mid n\), and put
\(i=\deg D=\ind A\) and \(Y=Y_h(A)\). For a finite extension \(E/F\),
restriction \(\res_{E/F}\) and transfer \(\cor_{E/F}\) are flat pullback
and proper pushforward along \(Y_E\to Y\). Restriction preserves degree,
transfer multiplies it by \([E:F]\), and \(\cor_{E/F}\res_{E/F}=[E:F]\)
\cite[Sections~1.4 and~1.7]{Fulton}.

\subsection{Points, modules and families}

The next lemma is well known; see \cite[Lemma~2.3]{CH} for the criterion,
\cite[Corollary~4.3]{CM} for the zero-cycles over \(E\) and
\cite[Theorem~1.3]{CH} for a stronger form of the last assertion.

\begin{lemma}\label{lem:points}
For an extension \(E/F\) one has \(Y(E)\ne\varnothing\) if and only if
\(\ind A_E\mid h\). In that case all \(E\)-points have the same class
and degree identifies \(\CH_0(Y_E)\) with \(\mathbb Z\). Over \(F\)
one has \(\ind(A)\,A_0(Y)=0\).
\end{lemma}

\begin{proof}
Write \(A_E=\operatorname{End}_{D'}(V)\) for a right vector space \(V\) over
a central division algebra \(D'/E\). A right ideal consists of the
endomorphisms with image in a given \(D'\)-subspace \(W\), and has
reduced dimension \((\deg D')\dim_{D'}W\). This gives the criterion
and the transitivity of \(A_E^\times\) on \(Y(E)\). The line from
\(1\) to a unit consists of units on an open subset containing both
endpoints. Acting on a point and extending the resulting map to
\(\mathbb P^1_E\) by properness shows that all \(E\)-points have the
same class. The same argument over finite extensions of \(E\),
followed by transfer, identifies the class of a closed point with its
degree times the class of an \(E\)-point. Finally, a maximal subfield of \(D\) has degree \(i\)
and splits \(A\). Restriction to it kills \(A_0(Y)\), since degree is
injective there, and transfer then shows that \(i\) kills \(A_0(Y)\).
\end{proof}

Call \(E\) a \emph{point field} if \(Y(E)\ne\varnothing\). For a finite
point field \(E\) write \(z_E\), or \(z_{E/F}\) when the base matters, for
the transfer of any \(E\)-point. If \(E'/E\) is finite then
\(z_{E'}=[E':E]z_E\). For \(K/F\) finite,
\(\res_{K/F}z_E=\sum_j z_{E_j/K}\) if \(E\otimes_FK=\prod_jE_j\) is a
product of fields, as it is when \(E\) or \(K\) is separable over \(F\).
A closed point with residue field \(E\) has class \(z_E\). The variety
\(Y\) is smooth and projective, as a form of a Grassmannian, so
\(\CH_0(Y)\) is generated by the classes \(z_E\) with \(E\) separable
over \(F\) \cite[Tag~0FH5]{Stacks}.

\begin{lemma}\label{lem:modules}
Up to conjugation, the unital étale subalgebras of the algebras
\(\Mat_s(D)\) whose geometric primitive idempotents have reduced rank
\(h\) are the products \(E=\prod_jK_j\) of finite separable point fields of
\(Y\), and \(s=h\dim_F(E)/i\).
\end{lemma}

\begin{proof}
Regard \(\Mat_s(D)\) as the endomorphism algebra of the right
\(D\)-space \(D^s\). The summand selected by a field factor \(K\) is a
right \(D_K\)-module. Its dimension over \(K\) must be \(ih\): over a
splitting field an idempotent of rank \(h\) acts by left multiplication
on the space of \(si\times i\) matrices, with image of dimension
\(hi\).
Conversely this dimension gives rank \(h\) at every embedding of
\(K\). A simple right \(D_K\)-module has \(K\)-dimension
\(i\ind D_K\). So the required module exists, and is then unique up
to isomorphism, exactly when \(\ind D_K\mid h\). Summing dimensions
over \(F\) gives the size \(s\), and module isomorphisms give the
conjugations.
\end{proof}

Extend the terms \emph{admissible} and \emph{R-link} to the
subalgebras in Lemma~\ref{lem:modules}, at fixed matrix size. The
first part of the next lemma is standard; compare
\cite[Lemma~3.1]{Kr}.

\begin{lemma}\label{lem:families}
Let \(V\to U\) be a finite étale cover of an open subset
\(U\subset\mathbb P^1_F\) containing two rational points \(t_0,t_1\),
and let \(V\to Y\) be a morphism over \(F\). Write \(E_0,E_1\) for the
algebras of the fibers of \(V\) at \(t_0,t_1\).

\textup{(i)} The pushforwards to \(Y\) of the two fibers have the same
class, so \(z_{E_0}=z_{E_1}\).

\textup{(ii)} The algebras \(E_0,E_1\), embedded in a matrix algebra
over \(D\) by Lemma~\ref{lem:modules}, are joined by an R-link up to
conjugation. The same is true if, in place of the map to \(Y\), the
cover carries a vector bundle of rank \(ih\) with an action of \(D\)
on the right.
\end{lemma}

\begin{proof}
For (i), normalize \(\mathbb P^1_F\) in the function field of each
component of \(V\). The resulting projective curves agree with \(V\)
over \(U\), and the maps to \(Y\) extend by properness. The divisor
\([t_0]-[t_1]\) is principal, and its pullback is the difference of
the fibers, with multiplicities one by étaleness. Pushforward multiplies
the image of each point by the residue degree, so the two fibers push
forward to \(z_{E_0}\) and \(z_{E_1}\).

For (ii), a map to \(Y\) gives a tautological bundle of right ideals
of rank \(nh\) on \(V\). Applying a diagonal matrix unit of
\(A=\Mat_{n/i}(D)\) on the right gives a right \(D\)-module bundle of
rank \(ih\), so it suffices to treat the second case. The direct image
of the bundle to \(U\) has an action of the algebra of the cover.
On an affine neighborhood of \(t_0,t_1\), lift \(D\)-bases at the two
points simultaneously by the Chinese remainder theorem. The lifts define
a map from a free right \(D\)-module to the direct image. Where this map
is invertible, it trivializes the direct image as a right
\(D\)-module. The action of the algebra of the cover is then a
family of admissible subalgebras, by the proof of
Lemma~\ref{lem:modules}.
\end{proof}

\subsection{The group completion}

Let \(P_h(D)\) be the set of R-classes of admissible subalgebras in all \(\Mat_s(D)\), \(s\ge1\), with a zero
adjoined. The product of
algebras on complementary blocks makes it a monoid: a product with a
fixed algebra preserves paths. Conjugation by a unit preserves
R-classes, by interpolation between the unit and the identity. In
particular the monoid is commutative, and by Lemma~\ref{lem:modules}
the class \([E]\) of \(E\) depends only on the \(F\)-algebra \(E\).
Write \(G=P_h(D)^{\mathrm{gp}}\) for its group completion.

\begin{lemma}\label{lem:extension}
If \(K\) is a finite separable point field of \(Y\) and \(J\) is an étale
\(K\)-algebra of rank \(l\), then \([J]=l[K]\) in \(P_h(D)\).
Consequently, for admissible subalgebras \(E,S\),
\[
 \dim_F(S)[E]=[E\otimes_FS]=\dim_F(E)[S].
\]
\end{lemma}

\begin{proof}
Since \([J]\) is the sum of the classes of the factors of \(J\), we may
assume that \(J=K[X]/(f)\) is a field, with \(f\) monic and separable of
degree \(l\). Put
\[
 g=\prod_{j=1}^{l}(X-t^j),\qquad f_t=(1-t^N)g+t^Nf,
\]
where \(N\) exceeds twice the \(t\)-adic valuation \(w_j\) of
\(g'(t^j)\) for every \(j\). Then \(f_t(t^j)\) has valuation at least
\(N\) and \(f_t'(t^j)\) has valuation \(w_j\), which is the sum of the
valuations of the differences \(t^j-t^k\), \(k\ne j\). By Hensel's lemma
\(f_t\) has a root in \(K((t))\) closer to \(t^j\) than any \(t^k\) with
\(k\ne j\), so it has \(l\) distinct roots there. Normalize
\(\mathbb A^1_K\) in the étale \(K(t)\)-algebra defined by \(f_t\). Over
\(K[[t]]\) the normalization is a product of \(l\) copies of \(K[[t]]\),
one for each root, and near \(t=1\) it is the polynomial model, which
is étale since \(f_1=f\) is separable. This gives a finite étale family
over an open subset of \(\mathbb A^1_K\) with fibers \(K^l\) and \(J\) at
\(0\) and \(1\).

Remove also the images of the excluded parameters
under the projection \(\mathbb A^1_K\to\mathbb A^1_F\). Since \(K/F\) is
separable, the family is finite étale over the resulting open subset of
\(\mathbb A^1_F\) as well, and the tensor product over \(K\) of
the right \(D_K\)-module of dimension \(ih\) over \(K\) with the family
satisfies the second hypothesis of Lemma~\ref{lem:families}(ii). The
last assertion follows by
applying the first over each factor of \(E\), then over each factor of
\(S\).
\end{proof}

\begin{proposition}\label{prop:completion}
The rule \([E]\mapsto z_E\) induces an isomorphism
\[
 \Phi\colon P_h(D)^{\mathrm{gp}}\ \simeq\ \CH_0(Y).
\]
\end{proposition}

\begin{proof}[Proof that \(\Phi\) is a surjective homomorphism]
An R-link has a finite étale spectral cover, the spectrum of its
tautological algebra. The action on \(D^s\) and
Lemma~\ref{lem:modules} give a point of \(Y\) over the function field of
each component of the cover. These points extend to a morphism from the
cover to \(Y\) by properness, and
Lemma~\ref{lem:families}(i) shows that \(\Phi\) is well defined. It is
surjective because the classes \(z_E\) with \(E\) separable over \(F\)
generate \(\CH_0(Y)\).

If \(F\) is finite, then \(A\) is split and \(Y(F)\ne\varnothing\).
Lemma~\ref{lem:extension} with \(K=F\) gives \([E]=\dim_F(E)[F]\) for
every admissible \(E\), so \(G\) is generated by \([F]\). Its image
\(z_F\) generates \(\CH_0(Y)\simeq\mathbb Z\) by Lemma~\ref{lem:points},
and \(\Phi\) is an isomorphism.
\end{proof}

For infinite \(F\) it remains to prove injectivity. A rational equivalence
between cycles of separable points can pass through closed points whose
residue fields are not separable over \(F\). Such a point gives no étale
algebra. Instead we cut it out together with an étale residual
intersection, and subtract this residual from an étale complete
intersection of the same multidegree.

\subsection{Residual intersections}

Let \(F\) be infinite. Fix \(N\ge1\), put \(Z=Y\times\mathbb P^N\), of
dimension \(d\), and fix a very ample line bundle \(\mathcal O_Z(1)\).
The algebra of a finite étale subscheme \(V\subset Z\) is admissible by
Lemma~\ref{lem:modules}, since the projection to \(Y\) gives the point
condition. Write \([V]\) for its class in \(G\), with
\([\varnothing]=0\). By Lemma~\ref{lem:families}(ii), applied to the
projection to \(Y\), the two marked fibers of a finite étale family of
subschemes of \(Z\) over an open subset of the line have the same class.

Let \(W\subset Z\) be a finite subscheme that is a local complete
intersection. For large integers \(e_1,\ldots,e_d\) choose sections
\(s_j\) of \(\mathcal O_Z(e_j)\) that vanish on \(W\) and whose common
zero scheme is \(X=W\sqcup V\) with \(V\) finite étale, and sections
\(s_j^0\) of the same bundles whose common zero scheme \(X_0\) is finite
étale. Put
\[
 v(W)=[X_0]-[V]\in G .
\]

\begin{lemma}\label{lem:residual}
\textup{(i)} Such choices exist, and \(v(W)\) does not depend on them
or on \(e_1,\ldots,e_d\) once these are sufficiently large.

\textup{(ii)} Let \(\mathcal W\subset Z\times B\) be finite and flat
over an open subset \(B\subset\mathbb A^1_F\), with fibers \(W_0,W_1\)
at two rational points that are local complete intersections. Then
\(v(W_0)=v(W_1)\).
\end{lemma}

\begin{proof}
At a point \(\xi\) of \(W\) the ideal \(I\) of \(W\) has
\(\dim_{\kappa(\xi)}I_\xi/\mathfrak m_\xi I_\xi=d\). For large \(e\),
Serre vanishing makes the map from sections of \(I(e)\) to
\(\bigoplus_\xi I_\xi/\mathfrak m_\xi I_\xi\) surjective, so we may
prescribe images of the \(s_j\) that form a basis at each \(\xi\). Then
the \(s_j\) cut out \(W\) near \(W\), by Nakayama's lemma. Let
\(\mathfrak m\) be the ideal of the reduced support of \(W\). Off \(W\),
sections of \(\mathfrak mI(e)\) separate geometric first-order jets for
large \(e\): multiply sections of a fixed twist of \(\mathfrak mI\),
globally generated off \(W\), by sections of powers of
\(\mathcal O_Z(1)\). Adding them does not change the prescribed images.
At a geometric point off \(W\), vanishing of \(j\le d\) of the sections and linear
dependence of their differentials impose at least
\(j+(d-j+1)=d+1\) conditions. Since \(Z\) has dimension \(d\), the
tuples for which this happens somewhere off \(W\) lie in a proper
closed subset. As \(F\) is infinite, a tuple outside it with the
prescribed images exists. The rest of its zero scheme is finite, and
étale because the differentials are independent at its geometric
points. The same argument with \(W=\varnothing\) gives \(X_0\).

For (ii) at fixed large \(e_j\), let \(\mathcal I\) be the ideal of
\(\mathcal W\), which is flat over \(B\), and shrink \(B\) to be affine.
By Serre vanishing for the kernel, sections of \(\mathcal I(e_j)\) map
onto sections over the two marked fibers. Lift the sections chosen at
the marks. Their common zero scheme \(\mathcal X\) has finite fibers
near the marks, by upper semicontinuity, and is finite over \(B\) after
shrinking. At points over the marks the \(d\) sections and a parameter
of \(B\) form a system of parameters of a regular local ring of
dimension \(d+1\). So \(\mathcal X\) is Cohen--Macaulay of dimension one
and flat over \(B\). Let \(\mathcal J\) be the ideal of \(\mathcal W\)
in \(\mathcal X\). By flatness of \(\mathcal W\), its fiber at a mark is
the ideal of \(W_b\) in \(X_b\), which vanishes near \(W_b\). By
Nakayama's lemma \(\mathcal J\) vanishes near \(\mathcal W\) over the
marks, so after shrinking \(B\) the family \(\mathcal W\) is open and
closed in \(\mathcal X\). Its complement is finite and flat, and étale
after shrinking since it is étale at the marks. So the residual classes
at the marks agree, and the empty family compares the two classes
\([X_0]\). With the constant family \(W\times B\) and the linear
interpolation of two tuples, the same argument shows that \(v(W)\) does
not depend on the choices at fixed \(e_j\).

To raise \(e_d\) by a large \(e\), choose \(s_1,\ldots,s_{d-1}\)
general through \(W\), so that off \(W\) they cut out a smooth curve, by
the jet count. Replace \(s_d\) by \(s_d\sigma\) for a general section
\(\sigma\) of \(\mathcal O_Z(e)\) that misses \(X\). The residual gains
the zero scheme of \(s_1,\ldots,s_{d-1},\sigma\), which is étale, so
its class is that of an étale complete intersection of multidegree
\((e_1,\ldots,e_{d-1},e)\). The same construction with
\(W=\varnothing\) adds the same class to \([X_0]\), and \(v(W)\) is
unchanged. Any entry may play the last role, and two large
multidegrees have a common enlargement.
\end{proof}

\begin{lemma}\label{lem:lengths}
Suppose that at each point \(\xi\) of \(W\) the ideal of \(W\) is
\((u_1,\ldots,u_{d-1},u_d^{\mu_\xi})\) for a regular system of
parameters \(u_1,\ldots,u_d\) of \(\mathcal O_{Z,\xi}\). Then
\(v(W)=\sum_\xi\mu_\xi\,v(\xi)\), where \(\xi\) on the right denotes
the reduced point. If \(W\) is étale, then \(v(W)=[W]\).
\end{lemma}

\begin{proof}
Choose \(s_1,\ldots,s_{d-1}\) through \(W\) with the images of
\(u_1,\ldots,u_{d-1}\) in \(\mathfrak m_\xi/\mathfrak m_\xi^2\) at each
\(\xi\), and general otherwise. They cut out a curve \(C\), smooth off
\(W\) and regular at each \(\xi\). In the discrete valuation ring
\(\mathcal O_{C,\xi}\) the ideal of \(W\) is the \(\mu_\xi\)-th power
of the maximal ideal, by length. For each \(\xi\) choose \(\mu_\xi\)
sections \(\sigma_k\) of large powers \(\mathcal O_Z(e_k)\), each of
order one on \(C\) at \(\xi\), missing the other points of \(W\) and the
residual points already chosen, and meeting \(C\) transversally
elsewhere. With \(s_1,\ldots,s_{d-1}\), the product of all the
\(\sigma_k\) cuts out \(W\) and the disjoint union of étale residuals
\(R_k\), and each \(\sigma_k\) alone cuts out \(\xi\sqcup R_k\). So
\(v(\xi)=c_k-[R_k]\), where \(c_k\) is the class of an étale complete
intersection of multidegree \((e_1,\ldots,e_{d-1},e_k)\). These classes
add in the last entry, as in the proof of Lemma~\ref{lem:residual}, and
summing gives the formula. If \(W\) is étale, then \(X=W\sqcup V\) is
itself an étale complete intersection, so \([X_0]=[X]=[W]+[V]\).
\end{proof}

\begin{lemma}\label{lem:tower}
Let \(N\) be large enough for the embeddings below. The value of a
closed point of \(Z\) with residue field \(K\) depends only on \(K\), and
we write it \(v(K)\). If \(K'/K\) is finite and \(Y(K)\ne\varnothing\),
then \(v(K')=[K':K]\,v(K)\).
\end{lemma}

\begin{proof}
Given two such points, interpolate their coordinates in \(Y\) over
\(K\) by units of \(A_K\), as in Lemma~\ref{lem:points}, and their
coordinates in a common affine chart of \(\mathbb P^N\). After removing
the images of finitely many parameters this gives a morphism
\(\Spec K\times B\to Z\times B\) over an open subset
\(B\subset\mathbb A^1_F\). It is finite, and a closed immersion at the
marks, hence near them by Nakayama's lemma. Lemma~\ref{lem:residual}(ii)
applies.

For the second assertion we may assume that \(K'=K[X]/(f)\) for a monic
irreducible \(f\) of degree \(l\), which need not be separable.
Interpolate linearly over \(K\) between \(f\) and a product of \(l\)
distinct linear factors. Embed the resulting finite free family over
the line in \(Z\times B\), using a fixed \(K\)-point of \(Y\), and
generators of \(K\) over \(F\) together with \(X\) as affine coordinates
in \(\mathbb P^N\). Its marked fibers are \(\Spec K'\) and \(l\)
disjoint copies of \(\Spec K\). They are reduced points, so
Lemmas~\ref{lem:residual}(ii) and~\ref{lem:lengths} give
\(v(K')=l\,v(K)\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:completion} for infinite \(F\)]
It remains to show that \(\Phi\) is injective. Let \(\alpha\in G\) with
\(\Phi(\alpha)=0\), and write \(\alpha=\sum_kn_k[K_k]\) with fields
\(K_k\). Choose a \(K_k\)-point of \(Y\), with image \(y_k\). The cycle
\(\sum_kn_k[K_k:\kappa(y_k)]\,y_k\) is a finite sum of cycles
\(\nu_*\dv(f)\), where \(\nu\colon C\to Y\) is the normalization of an
integral curve and \(f\) is a rational function on \(C\). Take \(N\)
large enough to embed each such \(C\) in \(\mathbb P^N\), and as in
Lemma~\ref{lem:tower} for all the points involved. For a cycle
\(\sum_ym_y\,y\) supported on these points put
\(\Psi(\sum_ym_y\,y)=\sum_ym_y\,v(\kappa(y))\).

Embed \(C\) in \(Z\) by its graph. A nonconstant \(f\) is finite and
flat over \(\mathbb P^1_F\), since \(C\) is a regular curve, and its
graph is a finite flat family of subschemes of \(Z\) whose fibers at
two rational points of the line, after a change of coordinate, are the
zeros and the poles of \(f\). At a closed point
\(c\) of \(C\) both local rings are regular, so the ideal of \(C\) in
\(\mathcal O_{Z,c}\) is generated by part of a regular system of
parameters. The remaining equation of a fiber is a power of a
uniformizer up to a unit. So the fibers have the form in
Lemma~\ref{lem:lengths}, and Lemmas~\ref{lem:residual}
and~\ref{lem:lengths} give
\(\sum_c\operatorname{ord}_c(f)\,v(\kappa(c))=0\). By
Lemma~\ref{lem:tower},
\(v(\kappa(c))=[\kappa(c):\kappa(\nu(c))]\,v(\kappa(\nu(c)))\), so
\(\Psi(\nu_*\dv(f))=0\). On the other hand
\(\Psi\bigl(\sum_kn_k[K_k:\kappa(y_k)]\,y_k\bigr)=\sum_kn_kv(K_k)=\alpha\),
by Lemma~\ref{lem:tower} and the étale case of
Lemma~\ref{lem:lengths}. Hence \(\alpha=0\).
\end{proof}

For \(h=1\) the proposition shows that degree is injective on
\(\CH_0(\SB_1(A))\) over every field. Indeed, objects of \(P_1(D)\) of the same
dimension are maximal étale subalgebras of one algebra \(\Mat_s(D)\). If
\(F\) is infinite, they have generators, and the line between two
generators joins them as in Section~\ref{sec:intro}. If \(F\) is finite,
then \(D=F\) and Lemma~\ref{lem:extension} applies.

\begin{proof}[Proof of Theorem~\ref{thm:stable}]
If \(T\times S^a\sim_RU\times S^a\), then \(z_T+az_S=z_U+az_S\) by
Proposition~\ref{prop:completion}, and \(z_T=z_U\). Conversely suppose
that \(z_T=z_U\) and let \(S\subset A\) be admissible. By the
proposition \([T]=[U]\) in the group completion, so
\([T]+[E]=[U]+[E]\) in \(P_h(D)\) for some \(E\). If \(E=0\) there is
nothing more to do. Otherwise add \(q-1\) further copies of \(E\) to
both sides. Since \(\dim_FS=q\), Lemma~\ref{lem:extension} gives
\(q[E]=a[S]\) with \(a=\dim_FE\). Hence \([T]+a[S]=[U]+a[S]\), which
is the assertion in \(\Mat_{1+a}(A)\).
\end{proof}

The two groups in the next lemma are known to be isomorphic
\cite[Corollary~4.2]{CM}. We also need the isomorphism to match the
classes \(z_E\), including those of point fields \(E\) that are not
separable over \(F\).

\begin{lemma}\label{lem:comparison}
Let \(A,A'\) be Brauer-equivalent algebras whose degrees are divisible
by \(h\). There is a unique isomorphism
\(\CH_0(Y_h(A))\simeq\CH_0(Y_h(A'))\) matching the classes \(z_E\) for
all finite point fields \(E\). It preserves degree and commutes with
finite restriction and transfer. If \(A=A_0\otimes_{F_0}F\) and
\(A'=A'_0\otimes_{F_0}F\) for a subfield \(F_0\subset F\), it also commutes
with \(\operatorname{Aut}(F/F_0)\).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:points} the varieties \(Y=Y_h(A)\) and
\(Y'=Y_h(A')\) have the same point fields. Send a closed point of \(Y\)
with residue field \(E\) to \(z_E\in\CH_0(Y')\). Let \(\nu\colon C\to Y\)
be the normalization of an integral curve. Its function field is a point
field, so there is a morphism \(C\to Y'\), by properness. For a closed
point \(c\) of \(C\) over \(y\in Y\), the rule sends
\(\nu_*[c]=[\kappa(c):\kappa(y)]\,y\) to
\([\kappa(c):\kappa(y)]\,z_{\kappa(y)}=z_{\kappa(c)}\), which is the
pushforward of \(c\) to \(Y'\). So principal divisors on \(C\) go to
zero. The same computation shows that \(z_E\) goes to \(z_E\) for every
finite point field \(E\), and interchanging \(A\) and \(A'\) gives the
inverse. The classes \(z_E\) with \(E\) separable generate, which gives
uniqueness. Degree and transfer act on the \(z_E\) by the same rules on
either side, and so does restriction to a finite extension \(K/F\): by
flat base change \(\res_{K/F}z_E=\sum_j\lambda_jz_{E_j/K}\), where the
local factors of \(E\otimes_FK\) have lengths \(\lambda_j\) and
residue fields \(E_j\).
For \(\sigma\in\operatorname{Aut}(F/F_0)\) the action on either side sends
\(z_E\) to \(z_{\sigma E}\), where \(\sigma E\) is the field \(E\) with
structure map \(F\xrightarrow{\sigma^{-1}}F\subset E\).
\end{proof}
\section{Transfers at the first index drop}\label{sec:transfer}

Suppose that a point of \(Y_h(A)\) is defined over the top of a tower
of extensions of degree \(p\). The first step that lowers the index of
\(A\) can occur far up the tower. To compare different towers it helps
to have one cycle, defined over the ground field, that can also be
computed from a subfield of the algebra at any such step. The spans of
all \(h\)-subsets of the geometric eigenlines of an element of the
division representative give this cycle.

In this section let
\[
 \begin{gathered}
  a=\ind A=p^n,\qquad h=p^m,\qquad n>m\ge1,\\
  r=a/h,\qquad b_0=\binom{a-1}{h-1},
 \end{gathered}
\]
let \(D\) be the division representative of \(A\), and put
\(Y=Y_h(A)\).

\subsection{The spectral cycle}

The interpolation of eigenvalues and projectors below is related to a
construction of C-Ramachandran and Hogadi \cite[Section~7.2]{CH}. Let
\(s\in D\) have distinct geometric eigenvalues. Over a Galois extension
of \(F\) containing the roots of its reduced characteristic polynomial,
the projector for the root \(u\) is
\[
  e_u(s)=\prod_{v\ne u}\frac{s-v}{u-v}.
\]
Summing the projectors in an \(h\)-subset gives an idempotent of
reduced rank \(h\). Its right ideal descends to the finite étale scheme
of unordered \(h\)-subsets. The pushforward to \(Y_h(D)\) of the cycle
of that scheme is called the \emph{spectral cycle}.

\begin{proposition}\label{prop:degree}
Let \(a=\ind A=p^n\) and \(h=p^m\) with \(n>m\ge1\), and put
\(Y=Y_h(A)\), \(r=a/h\) and \(b_0=\binom{a-1}{h-1}\).
The spectral cycle has a class \(S\) independent of \(s\), natural
under field extension. Its degree is
\(rb_0\), with \(p\nmid b_0\), and \(\deg\CH_0(Y)=r\mathbb Z\).
\end{proposition}

\begin{proof}
A primitive element of a separable maximal subfield of \(D\) has distinct
geometric eigenvalues. Between any two choices of \(s\) interpolate
along their line, removing the zeros of the discriminant. The
unordered \(h\)-subsets of roots form a finite étale cover with a
morphism to \(Y_h(D)\), and Lemma~\ref{lem:families}(i) gives equality
of the endpoint classes. The construction commutes with extension of
scalars. In particular \(S_K\) can be computed from any element of
\(D_K\) with distinct geometric eigenvalues, even when the index drops
over \(K\).

Counting subsets gives \(\deg S=\binom ah=rb_0\). For \(1\le i<h\) the
integers \(a-i\) and \(i\) have the same \(p\)-adic valuation, so
\(b_0=\prod_{i=1}^{h-1}\frac{a-i}{i}\) is prime to \(p\). A finite
point field \(E\) satisfies \(a\mid[E:F]\ind A_E\) and
\(\ind A_E\mid h\), so \(r\mid[E:F]\). Conversely, a maximal subfield of
\(D\) gives a class of degree \(a\), the class \(S\) has degree \(rb_0\), and
\(\gcd(a,rb_0)=r\).
Lemma~\ref{lem:comparison} carries this over to \(Y_h(A)\).
\end{proof}

We call \(S\) the \emph{spectral class}. The image of the degree map is
known; see \cite[Lemma~7.1]{Kr} when the characteristic does not divide
the index, and \cite[Theorem~3.4]{CH} in general.

\subsection{Generation by transfers}

\begin{proposition}\label{prop:transfer}
Let \(\ind A=p^n\) and \(h=p^m\) with \(n>m\ge1\), and let
\(Y=Y_h(A)\). Then
\[
 A_0(Y)=\sum_{\ind A_E=ph}\cor_{E/F}A_0(Y_E),\qquad pA_0(Y)=0,
\]
where \(E/F\) ranges over finite separable extensions, including \(E=F\).
\end{proposition}

By Lemma~\ref{lem:comparison} we may take \(A=D\). If
\(n=m+1\), then \(\ind A=ph\), and the term \(E=F\) of the sum is
\(A_0(Y)\) itself, so the first assertion holds. The second assertion is
proved for all \(n>m\) at the end of the argument. Suppose now that
\(n\ge m+2\), and put
\[
 U_F=\sum_{\ind D_E=a/p}\cor_{E/F}A_0(Y_E).
\]
Define \(U_K\) in the same way over separable extensions \(K\) for which
\(D_K\) is division. For \(K/F\) finite and separable, transitivity gives
\(\cor_{K/F}U_K\subset U_F\). Hence a congruence modulo \(U_F\)
between classes of equal degree can be checked after a finite
separable extension \(K/F\) of degree prime to \(p\). Such an extension
preserves the index, and transfer puts \([K:F]\) times the difference
in \(U_F\). This multiplier is invertible on \(A_0(Y)/U_F\), which is
killed by \(a\).

For a cyclic subfield \(L\subset D\) of degree \(p\), the algebra
\(D_L\) has index \(a/p\). Choose a class \(\xi_L\) of degree \(r/p\)
on \(Y_L\) by Proposition~\ref{prop:degree}, and set
\(u_L=\cor_{L/F}\xi_L\). Modulo \(U_F\) this does not depend on the
choice. If \(D_K\) is division, \(L\otimes_FK\) embeds in \(D_K\) and
is a field \(LK\), and \(\res_{K/F}u_L\) represents \(u_{LK}\).

\begin{lemma}\label{lem:cyclic-transfer}
Let \(n\ge m+2\). For every cyclic subfield \(L\subset D\) of degree
\(p\) one has \(S\equiv b_0u_L\pmod{U_F}\).
\end{lemma}

\begin{proof}
Let \(M\) be a separable maximal subfield of \(C_D(L)\) over \(L\). It is
a separable maximal subfield of \(D\) containing \(L\). If \(T\) is
another cyclic subfield of degree \(p\) in \(M\), then
\(u_L\equiv u_T\). Indeed \([LT:F]=p^2\) and \(\ind D_{LT}=a/p^2\ge h\),
so there is a class of degree \(r/p^2\) over \(LT\), by
Proposition~\ref{prop:degree} or, if \(r=p^2\), from a rational point.
Its transfers to \(L\) and \(T\) have degree \(r/p\), and either route
to \(F\) gives the same class.

Pass to the fixed field of a Sylow \(p\)-subgroup in the Galois group
of the normal closure of \(M/F\). Its degree is prime to \(p\), so the
congruence descends, and \(M\) and \(L\) remain fields. Keep the
notation \(F,M,L\), and let \(\Omega/F\) be a finite Galois
\(p\)-extension containing \(M\).

Compute \(S\) with a primitive element of \(M\). Its eigenlines are
indexed by the \(a\) embeddings of \(M\) into \(\Omega\). An orbit of
\(h\)-subsets contributes \(z_E\), where \(E\) is the fixed field of
the stabilizer of a subset in the orbit. There is a tower of cyclic
steps of degree \(p\) from \(F\) to \(E\), since a maximal subgroup of
a finite \(p\)-group is normal of index \(p\). Let \(K'/K\) be the
first step lowering the index. Then \(\ind D_K=a\),
\(\ind D_{K'}=a/p\), and \(r\mid[E:K]\) since \(a\mid[E:K]\ind D_E\) and
\(\ind D_E\mid h\). We claim that
\[
 z_E\equiv\frac{[E:F]}{r}u_L\pmod{U_F}.
\]

If \([E:K]>r\), then \(r\mid[E:K']\) since these degrees are powers of
\(p\). Over \(K'\) the classes
\[
 z_{E/K'}\quad\text{and}\quad
 \frac{[E:K']}{r}\res_{K'/F}u_L
\]
have equal degree. Their difference transfers into \(U_F\), which
gives the claim.

If \([E:K]=r\), then \(K'\) and \(LK\) embed in a common maximal subfield
of \(D_K\). To see this, let \(G=\Gal(\Omega/K)\) and
\(H=\Gal(\Omega/E)\). Since \(M\otimes_FK\) is a field, \(G\) acts
transitively on the \(a\) embeddings of \(M\). For an embedding
\(\iota\) in the chosen subset let \(G_\iota\) be its stabilizer. Then
\[
 |H\iota|=\frac{|H|}{|H\cap G_\iota|}
 \ \ge\ \frac{|G|}{r|G_\iota|}=h .
\]
The subset is \(H\)-stable of size \(h\), so equality holds. Hence
\(G_\iota\subset H\) and \(E\subset\iota(MK)\). This field contains
\(K'\subset E\), and also \(LK\), by normality of \(LK/K\). It embeds
in \(D_K\), because \(MK\) does. The comparison at the start of the
proof, over \(K\), gives \(u_{K'}\equiv\res_{K/F}u_L\pmod{U_K}\).
Here \(z_{E/K'}\) has degree \(r/p\), so its transfer to \(K\)
represents \(u_{K'}\). Transfer to \(F\) gives the claim since
\([K:F]=[E:F]/r\).

Summing the claim over the orbits proves the lemma, because the sum of
their sizes is \(rb_0\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:transfer}]
Continue with \(n\ge m+2\). We show that every finite separable point
field \(E/F\) satisfies
\[
 b_0z_E\equiv\frac{[E:F]}{r}S\pmod{U_F}.
\]
Pass to the fixed field of a Sylow \(p\)-subgroup for the normal
closure of \(E/F\). The restriction of \(z_E\) is a sum of classes for
the field factors of the base change of \(E\), whose degrees add to
\([E:F]\). It suffices to treat one factor. Write \(F\) for the new
base and \(E\) for the factor, and let \(K'/K\) be the first index
drop in a tower of cyclic steps of degree \(p\) from \(F\) to \(E\).
Since \([K':K]\ind D_{K'}=a\), the field \(K'\) embeds in \(D_K\).
Over \(K'\) the class \(z_{E/K'}\) has degree
\(\frac{[E:K]}{r}\cdot\frac{r}{p}\). Transfer to \(K\) and
Lemma~\ref{lem:cyclic-transfer} give
\[
 b_0z_{E/K}\equiv\frac{[E:K]}{r}b_0u_{K'}
              \equiv\frac{[E:K]}{r}S_K\pmod{U_K},
\]
and transfer to \(F\) gives the relation, since
\(\cor_{K/F}S_K=[K:F]S\).

The classes \(z_E\) with \(E\) separable generate \(\CH_0(Y)\), and in
a combination of them of total degree zero the coefficients of \(S\)
add to zero. Thus \(b_0\) kills \(A_0(Y)/U_F\),
which is also killed by \(a\). Since \(p\nmid b_0\), it follows that
\(A_0(Y)=U_F\). Repeating this over the extensions in the definition of
\(U_F\), with \(h\) fixed, lowers the index to \(ph\) and gives the first
assertion.

For the second assertion it now suffices to treat index \(ph\). Take a separable
maximal subfield of the division representative and pass to the fixed
field of a Sylow \(p\)-subgroup for its normal closure. The maximal
subfield remains a field and contains a subfield of degree \(p\).
Over that subfield the index is \(h\), so restriction kills the degree
kernel by Lemma~\ref{lem:points}. Transfer gives annihilation by \(p\)
over the Sylow fixed field, and hence over the original field because
the kernel is killed by a power of \(p\).
\end{proof}
\section{Vanishing at small ideal dimensions}\label{sec:vanishing}

When the index is \(ph\), a separable subfield of degree \(p\) in the division
algebra gives a point of \(Y_h\) over that subfield. The question is
whether all these points have the same transfer. At \(h=p\) the
spectral cycle answers it. At \(h=4\) and \(p=2\), the period enters
through the descent of a quaternion algebra.

\begin{proposition}\label{prop:vanishing}
Let \(A\) be a central simple algebra of index \(p^n\), let
\(h=p^m\) with \(n>m\ge1\), and suppose that \(m=1\), or that
\(p=m=2\) and \(2[A]=0\). Then \(A_0(Y_h(A))=0\).
\end{proposition}

For \(p=2\) and \(m=1\) this is known in characteristic not two if the
index of \(A\) divides four or its period is two \cite[Theorem~7.3]{Kr},
and for period two in every characteristic \cite[Corollary~8.4]{CM}.

By Proposition~\ref{prop:transfer} it suffices
to prove vanishing at index \(ph\), since the condition \(2[A]=0\) persists under extension.
By Lemma~\ref{lem:comparison} we may take \(A=D\) division of degree
\(ph\).

It also suffices to treat fields with pro-\(p\) absolute Galois group.
The fixed field of a Sylow pro-\(p\) subgroup of the absolute Galois
group is a union of finite separable extensions of degree prime to \(p\). The
algebra stays division over each of them, hence over the union. If a
degree-zero class vanishes over the union, a rational equivalence that
shows this is defined over a finite stage. Transfer then kills the
class by a number prime to \(p\), and \(p\) kills it by
Proposition~\ref{prop:transfer}.

So let \(F\) be \(p\)-special for the rest of the section, that is, let
its absolute Galois group be pro-\(p\). Finite separable extensions of
\(F\) are again \(p\)-special and admit towers of steps of degree \(p\).
These steps are cyclic, since a transitive \(p\)-group of permutations of
\(p\) letters has order \(p\). In particular every separable subfield of \(D\) other than
\(F\) contains a cyclic subfield of degree \(p\). The field \(F\) is
infinite, since a finite division ring is commutative.

\subsection{A pencil fixing a cyclic field}

Let \(h=p\), so \(D\) has degree \(p^2\), and fix a separable subfield
\(L\subset D\) of degree \(p\). To compare the fields commuting with
\(L\), vary the element of \(D^\times\) that induces a fixed generator
of \(\Gal(L/F)\). Its \(p\)-th power lies in the centralizer of \(L\),
and the roots of the reduced characteristic polynomial of this power
give points of \(Y_p(D)\).

\begin{lemma}\label{lem:pencil}
Let \(F\) be \(p\)-special, let \(D\) be a central division algebra of
degree \(p^2\) over \(F\), and let \(L\subset D\) be a separable subfield
of degree \(p\). There are separable subfields \(M\subset D\) of degree
\(p\) commuting with \(L\) and satisfying \([LM:F]=p^2\). All of them give the same class
\(z_M\) on \(Y_p(D)\).
\end{lemma}

\begin{proof}
Fix a generator \(\sigma\) of \(\Gal(L/F)\) and put
\[
 C=C_D(L),\qquad
 V=\{t\in D\mid t\ell=\sigma(\ell)t\text{ for all }\ell\in L\}.
\]
The algebra \(C\) is division of degree \(p\) over \(L\). For
\(t\in V\) let \(f_t\) be the reduced characteristic polynomial of
\(t^p\in C\) over \(L\). If \(t\ne0\), conjugation by \(t\) on \(C\)
is \(\sigma\)-semilinear and fixes \(t^p\), so \(\sigma(f_t)=f_t\).
Thus \(f_t\) has coefficients in \(F\). They are
\(L\)-valued polynomial functions on \(V\), with values in \(F\) at the
rational points, hence everywhere by density.

Let \(U\subset V\) be the open subset where \(t\) is invertible and \(f_t\)
has distinct roots. Over an algebraic closure the \(p\) eigenspaces of
\(L\) have dimension \(p\), and an element of \(V\) is given by
arbitrary linear maps between successive spaces in the cyclic order
given by \(\sigma\). Taking the
identity for all but one map, and a diagonal matrix with distinct
nonzero entries for the last, shows that \(U\ne\varnothing\). By
density \(U(F)\ne\varnothing\).

For \(t\in U(F)\) the polynomial \(f_t\) is a power of the minimal
polynomial of \(t^p\) over \(L\), hence equal to it. So it is
irreducible over \(L\), and also over \(F\). The field \(M=F[t^p]\)
is separable of degree \(p\), and \([LM:F]=p^2\).

Join two parameters in \(U(F)\) by their line in \(V\), restricted to
\(U\). The roots of \(f_t\) give a finite étale cover of degree \(p\).
Each root occurs once in each of the \(p\) eigenspaces of \(L\), since
the characteristic polynomials there are conjugates of a polynomial
over \(F\). The spectral projector for a root, formed from \(t^p\),
therefore has rank \(p\), and its right ideal gives a map from the
cover to \(Y_p(D)\). At either end the fiber is \(\Spec M\) for the
corresponding \(M\). Lemma~\ref{lem:families}(i) gives equality of the
two classes.

Conversely, let \(M\) satisfy the conditions of the lemma. By
Skolem--Noether, the automorphism of \(LM/M\) extending \(\sigma\) is
induced by a unit \(t\) of \(C_D(M)\). Then \(t\in V\), and \(t^p\)
centralizes the maximal subfield \(LM\), so it lies in \(LM\). It is
fixed by conjugation by \(t\), so it lies in \(M\). If \(t^p\in F\),
replace \(t\) by \(ut\) for some \(u\in M^\times\) with
\(u^p\notin F\). This multiplies \(t^p\) by \(u^p\). Such a \(u\) exists
by density, since after splitting the separable algebra \(M\) the power
map is coordinatewise. Now
\(t^p\) generates \(M\) over \(F\), so it has degree \(p\) over \(L\)
and \(t\in U(F)\).
\end{proof}

\begin{lemma}\label{lem:prime-square}
Let \(F\) be \(p\)-special and let \(D\) be a central division algebra of
degree \(p^2\) over \(F\). For every separable
subfield \(L\subset D\) of degree \(p\) the spectral class \(S\) of
Proposition~\ref{prop:degree} on \(Y_p(D)\) is \(b_0z_L\), where
\(b_0=\binom{p^2-1}{p-1}\).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:pencil}, \(L\) lies in a maximal subfield \(N=LM\)
with Galois group \(C_p\times C_p\). The \(p+1\) subfields of degree
\(p\) in \(N\) all have the same class: for any two, apply
Lemma~\ref{lem:pencil} with a third one in place of \(L\).

Compute \(S\) with a primitive element of \(N\). The Galois group acts
regularly on the eigenlines. A \(p\)-subset with nontrivial stabilizer
is a coset of a subgroup of order \(p\). Each such subgroup gives one
orbit of size \(p\), with residue field the fixed field of the
subgroup. All remaining orbits have size \(p^2\) and contribute
\(z_N=pz_L\). Thus
\[
 S=(p+1)z_L+\frac{b_0-p-1}{p}\,z_N=b_0z_L .
\]
\end{proof}

\subsection{Paths of quadratic subfields}

Now let \(p=2\). A separable quadratic subfield has a generator \(x\)
with \(x^2\in F\) if \(\operatorname{char}F\ne2\), and with
\(x^2+x\in F\) if \(\operatorname{char}F=2\). We use such generators
throughout.

\begin{lemma}\label{lem:commuting-quadratic}
Let \(D\) be a central division algebra of degree eight over \(F\) with
\(2[D]=0\). Two distinct commuting separable
quadratic subfields of \(D\) are joined by an R-link.
\end{lemma}

\begin{proof}
Let \(x,y\) generate the two fields. The
field \(E=F[x,y]\) is biquadratic, and its third quadratic subfield is
\(R=F[w_0]\), where \(w_0=xy\) if \(\operatorname{char}F\ne2\) and
\(w_0=x+y\) if \(\operatorname{char}F=2\). The nontrivial automorphism
of \(E/R\) moves both \(x\) and \(y\). The path will use a quaternion
algebra over \(R\) that contains \(E\).

Put \(B=C_D(R)\), of degree four over \(R\), and \(H=C_B(E)\), a
quaternion algebra over \(E\). Then \([B]=\res_{R/F}[D]\) and
\([H]=\res_{E/R}[B]\), and the assumption on the period gives
\[
 \cor_{E/R}[H]=2[B]=0 .
\]
By the Albert--Riehm--Scharlau criterion \cite[Theorem~3.1(2)]{ARS},
\(H\) has an involution inducing the nontrivial automorphism of
\(E/R\). It commutes with quaternion conjugation, because the reduced
trace respects semilinear anti-isomorphisms. The composite is a
semilinear automorphism of order two, and by Galois descent its fixed
algebra \(H_0\) is a quaternion algebra over \(R\). Hence
\(C_B(H_0)\) is a quaternion algebra over \(R\), and it contains \(E\)
since \(E\) centralizes \(H\).

By Skolem--Noether a unit \(j\) of \(C_B(H_0)\) induces the nontrivial
automorphism of \(E/R\).
Its square lies in the maximal subfield \(E\) of \(C_B(H_0)\) and is
fixed by conjugation by \(j\), so \(j^2=c+\delta w_0\) with
\(c,\delta\in F\). If \(\delta=0\), replace \(j\) by \(\mu j\), with
\(\mu=1+w_0\) if \(\operatorname{char}F\ne2\) and \(\mu=w_0\) if
\(\operatorname{char}F=2\). Since \(j\) commutes with \(R\), this
multiplies \(j^2\) by \(\mu^2\), which has nonzero \(w_0\)-coefficient.
So we may assume \(\delta\ne0\).

If \(\operatorname{char}F\ne2\), conjugation by \(j\) changes the signs
of \(x\) and \(y\). Put
\[
 x_\lambda=x+\lambda j-\frac{\delta}{2}\lambda^2y .
\]
Since \(j\) anticommutes with \(x\) and \(y\), and the mixed term
\(-\delta\lambda^2xy\) cancels the \(w_0\)-part of \(\lambda^2j^2\),
one finds \(x_\lambda^2\in F[\lambda]\). The span of \(1,x_\lambda\) is
\(F[x]\) at \(\lambda=0\) and \(F[y]\) at \(\lambda=\infty\), where
\(x_\lambda\) is replaced by \(\lambda^{-2}x_\lambda\) near infinity.

If \(\operatorname{char}F=2\), conjugation by \(j\) adds \(1\) to \(x\)
and \(y\), so \(xj+jx=j\). Put
\[
 t=\frac{\lambda^2}{\lambda^2+\delta},\qquad
 s=\frac{\lambda}{\lambda^2+\delta},\qquad
 x_\lambda=x+tw_0+sj .
\]
Since \(w_0\) commutes with \(x\) and \(j\), and \(t^2+t=\delta s^2\),
\[
 x_\lambda^2+x_\lambda=x^2+x+t^2(w_0^2+w_0)+s^2c\in F(\lambda).
\]
At \(\lambda=0\) and \(\lambda=\infty\) the element \(x_\lambda\) is
\(x\) and \(x+w_0=y\).

In both cases the spans of \(1\) and \(x_\lambda\) are étale subalgebras
of dimension two on an open subset containing both marks, and the ranks
of the idempotents are constant there. This is the R-link.
\end{proof}

\begin{lemma}\label{lem:common-quadratic}
Suppose that \(F\) is \(2\)-special, that is, its absolute Galois group is
pro-\(2\). Let \(D\) be a central division algebra over \(F\) of degree \(2e\) with
\(e\ge2\) a power of two, and let \(L,T\subset D\) be separable quadratic
subfields. There are \(g\in D^\times\)
and a separable quadratic subfield \(N\subset D\), different from \(L\) and
\(gTg^{-1}\), that commutes with both.
\end{lemma}

If \(D\) has period two and \(\operatorname{char}F\ne2\), Barry and Chapman
found a quadratic subfield that commutes with both \(L\) and \(T\), with no
conjugation \cite[Proposition~3.2]{BC}.

\begin{proof}
Let \(x,y\) generate \(L,T\). If \(\operatorname{char}F\ne2\) put
\(v=xy+yx\), which commutes with \(x\) and \(y\) since \(x^2\) and
\(y^2\) are central. If \(\operatorname{char}F=2\) put \(v=(x+y)^2\).
With \(x^2+x=\alpha\) and \(y^2+y=\beta\) in \(F\), one has
\(v=\alpha+\beta+x+y+xy+yx\) and
\(x(y+xy+yx)=xyx+\alpha y=(y+xy+yx)x\), so again \(v\) commutes with
\(x\), and likewise with \(y\). We claim that after a suitable
conjugation of \(y\) the elements \(x,y\) do not commute and \(F[v]\)
is a separable field of degree \(e\).

Over an algebraic closure write \(x\) as a block diagonal matrix with
two scalar blocks of size \(e\). Require the upper right block of the conjugate of \(y\) to be
invertible and the first diagonal block of \(v\) to have \(e\)
distinct eigenvalues. The first condition rules out commutation with
\(x\). Since \(v\) commutes with \(x\), it is block diagonal, and
commutation with \(y\) makes its two blocks similar through the
invertible block. So the minimal polynomial of \(v\) has degree \(e\)
and distinct roots.

These open conditions can be met. Pair the coordinates of the two
blocks. If \(\operatorname{char}F\ne2\) use on each pair
\[
 x=\begin{pmatrix}\rho&0\\0&-\rho\end{pmatrix},\qquad
 y=\begin{pmatrix}u&1\\ \beta-u^2&-u\end{pmatrix},\qquad
 \beta=y^2 .
\]
Then \(v\) is the scalar \(2\rho u\) on the pair. If
\(\operatorname{char}F=2\), choose \(\tau\) with \(\tau^2+\tau=\beta\)
and use
\[
 x=\rho+\begin{pmatrix}0&0\\0&1\end{pmatrix},\qquad
 y=\tau+\begin{pmatrix}u&1\\ u^2+u&1+u\end{pmatrix}.
\]
Then \(v\) is the scalar \((\rho+\tau)^2+u\) on the pair. In both
cases choose \(e\) distinct values of \(u\). This \(y\) is conjugate to the original one,
since it has the same two eigenvalues, each with multiplicity \(e\).
Density of the rational units gives a conjugation over \(F\). The
minimal polynomial of \(v\) does not change under extension of
scalars, so it is separable of degree \(e\), and \(F[v]\) is a field
since \(D\) is division.

The field \(F[v]\) has degree \(e\ge2\). Since \(F\) is \(2\)-special, the
proper open subgroup of its absolute Galois group fixing \(F[v]\) lies in
an open subgroup of index two, whose fixed field is a quadratic subfield
\(N\) of \(F[v]\). It commutes with \(x\) and \(y\), and differs from
\(F[x]\) and \(F[y]\) because \(x\) and \(y\) do not commute.
\end{proof}

\begin{lemma}\label{lem:quadratic-transfers}
Suppose that \(F\) is \(2\)-special. Let \(D\) be a central division
algebra of degree eight over \(F\) with \(2[D]=0\). All separable
quadratic subfields of \(D\) have the same class on \(Y_4(D)\).
\end{lemma}

\begin{proof}
Conjugate subfields have the same class. For \(L,T\) and \(N\) as in
Lemma~\ref{lem:common-quadratic}, Lemma~\ref{lem:commuting-quadratic}
joins \(L\) to \(N\) and \(N\) to \(gTg^{-1}\) by R-links. These
preserve the class by Proposition~\ref{prop:completion}.
\end{proof}

\subsection{All point fields}

\begin{proof}[Proof of Proposition~\ref{prop:vanishing}]
By the reductions above, \(D\) has degree \(ph\) and \(F\) is
\(p\)-special. If \(m=1\) put \(c=b_0\) and
\(Z=S\). If \(p=m=2\) fix a separable quadratic subfield \(L\subset D\),
which exists in a separable maximal subfield, and put
\(c=1\) and \(Z=z_L\). Then \(\deg Z=pc\) and \(p\nmid c\). For every
finite separable \(K/F\) over which \(D_K\) is division and every separable
subfield \(K'\) of \(D_K\) of degree \(p\) over \(K\) we have
\[
 c\,z_{K'/K}=\res_{K/F}Z .
\]
For \(m=1\) this is Lemma~\ref{lem:prime-square} over \(K\). In the
other case \(L\otimes_FK\) is a field by its embedding in \(D_K\), and
Lemma~\ref{lem:quadratic-transfers} applies over \(K\).

Let \(E/F\) be a finite separable point field, and let \(K'/K\) be the first
step lowering the index in a tower from \(F\) to \(E\) of cyclic steps
of degree \(p\). Then \(D_K\) is division and \(\ind D_{K'}=h\), so
\(K'\) embeds in \(D_K\). The variety has a point over \(K'\), and
hence
\[
 c\,z_E=[E:K']\,\cor_{K/F}(\res_{K/F}Z)=\frac{[E:F]}{p}\,Z .
\]
These classes \(z_E\) generate \(\CH_0(Y)\), so \(c\) kills the degree
kernel. So does \(p\), by
Proposition~\ref{prop:transfer}. Since \(p\nmid c\), it follows that
\(A_0(Y)=0\).
\end{proof}

This proves Theorem~\ref{thm:torsion}(i). In the situation of
Corollary~\ref{cor:subfields}(i), two separable subfields of degree
\(p^{n-m}\) have classes of the same degree. The classes agree by
Proposition~\ref{prop:vanishing}, and Theorem~\ref{thm:stable} gives the
assertion.
\section{Two classes from a single symbol}\label{sec:symbol}

Tensoring a division algebra with a symbol gives two ways to construct
a zero-cycle of degree \(p\). Before twisting by the symbol, a group
of order \(p^2\) acts on the variety of ideals. One cycle comes from
its fixed scheme and the other from an orbit disjoint from it. The
question is whether the resulting cycles on the twist are rationally
equivalent.

Let \(h=p^m\) with \(m\ge2\). Let \(k\) be a field containing a
primitive \(p\)-th root of unity \(\zeta\), and also \(\sqrt{-1}\) if
\(p=2\). Thus \(\operatorname{char}k\ne p\), and \(C_p\simeq\mu_p\) over \(k\). Let \(B\) be a central division algebra of degree \(h\) over
\(k\), and put
\[
 T=\SB_{h/p}(B),\qquad F=k(a,b),\qquad Q=(a,b)_p,
\]
where \(a,b\) are independent variables. The symbol algebra \(Q\) has
generators \(x,y\) with \(x^p=a\), \(y^p=b\), \(yx=\zeta xy\). Set
\[
 D=B_F\otimes_FQ,\qquad Y=Y_h(D).
\]
The maps to \(Y\) from \(T_F\) and \(\SB_1(Q)\) send right ideals
\(I,J\) to
\[
 I\otimes_FQ,\qquad B_F\otimes_FJ,
\]
which have reduced dimension \(h\). Choose a class of degree \(p\) in
\(\CH_0(T)\), which exists by Proposition~\ref{prop:degree}, and let
\(z_B\in\CH_0(Y)\) be the image of its extension to \(F\). The choice will
not matter, since only the degree is used below. Let \(z_Q\) be the image
of the class of degree \(p\) on \(\SB_1(Q)\), which exists because
\(F(\sqrt[p]{a})\) splits \(Q\) and is unique by
\cite[Theorem~7.3]{Kr}.

\subsection{The cyclic test}

The degree image on \(T\) is \(p\mathbb Z\) by
Proposition~\ref{prop:degree}. Hence there is a map
\[
 d_p\colon\CH_*(T;\mathbb F_p)\longrightarrow\mathbb F_p
\]
that discards all dimensions except zero and sends the reduction of an
integral zero-cycle \(\alpha\) to \(\deg(\alpha)/p\bmod p\). This is
well defined: if \(\alpha=p\beta\), then \(\deg(\alpha)/p=\deg\beta\) is
divisible by \(p\). When \(C_p\) or \(C_p\times C_p\) acts trivially on
\(T\), the elements of its equivariant Chow groups with coefficients in
\(\mathbb F_p\) are polynomials in the character classes, that is, in
the first Chern classes of characters, with coefficients in
\(\CH_*(T;\mathbb F_p)\), as recalled below. The map \(d_p\) is applied to
these coefficients and extended linearly over the fraction field of the
polynomial ring in the character classes, and the dimension that it
tests is their dimension on \(T\).

Let a generator \(g\) of \(C_p\) act on \(T^p\) by the \emph{rotation}
\((I_i)_i\mapsto(I_{i+1})_i\), with indices modulo \(p\). Write
\(j\colon T\to T^p\) for the diagonal and \(t\) for the first Chern
class of the character \(g\mapsto\zeta\). For a normal bundle \(N\)
write \(e(N)\) for its equivariant top Chern class. For
\(\gamma\in\CH^{C_p}_*(T^p;\mathbb F_p)\), in the grading by dimension
recalled below, put
\[
 \mathcal R_t(\gamma)
   =d_p\left(\frac{j^*\gamma}{e(N_{T/T^p})}\right)
   \in\mathbb F_p(t).
\]
Pullback along the inclusion of a fixed locus means the refined Gysin
pullback. The Euler class in the denominator is shown to be invertible
below. The condition on \(B\), called the \emph{cyclic test}, is that
\[
 \mathcal R_t(\gamma)=0
   \quad\text{for every }\gamma\in\CH^{C_p}_1(T^p;\mathbb F_p).
 \qquad\text{(R)}
\]

\begin{proposition}\label{prop:symbol}
Let \(B\) be a central division algebra of degree \(h=p^m\) over \(k\),
with \(m\ge2\), and let \(D=B_F\otimes_FQ\) with \(k\), \(F\),
\(Q\), \(z_B\) and \(z_Q\) as at the start of this section. Then \(D\) is division of degree \(ph\). If
\(B\) satisfies \(\mathrm{(R)}\), then \(z_B-z_Q\) has order \(p\) in
\(A_0(Y_h(D))\).
\end{proposition}

It is well known that \(D\) is division. To see this, consider first the subring generated by
\(B\) and \(x^{\pm1},y^{\pm1}\). Give \(x,y\) the bidegrees
\((1/p,0)\) and \((0,1/p)\), so that \(a,b\) have bidegrees \((1,0)\) and
\((0,1)\), and give \(B\) degree zero. The monomials \(x^iy^j\) with
\(i,j\in\mathbb Z\) form a basis of this ring over \(B\) with distinct
bidegrees. In lexicographic order the least terms of two nonzero elements
multiply to a nonzero least term, since \(B\) is division and
interchanging \(x\) and \(y\) introduces only a power of \(\zeta\). So the
ring is a domain. Inverting the nonzero elements of its central subring
\(k[a^{\pm1},b^{\pm1}]\) gives \(D\), which is therefore a
finite-dimensional domain over \(F\), hence a division algebra, of
degree \(ph\).

To distinguish the classes, we first express \(\CH_0(Y)\) as the
quotient of a \(C_p\times C_p\)-equivariant Chow group by the multiples
of two character classes. The subgroups of order \(p\) in
\(C_p\times C_p\) then explain why the single cyclic test suffices for
both relations.

\subsection{The quotient by two characters}

For a linear algebraic group \(L\) acting on \(W\), use the dimension
grading of equivariant Chow groups \cite[Section~2.2]{EG}. Let \(U\) be
an open subset of a representation of dimension \(d\) on which \(L\)
acts freely, with complement of large codimension. Then \(\CH_i^L(W)\)
is computed in dimension \(i+d-\dim L\) on the \emph{mixed space}
\((W\times U)/L\). Localization, homotopy
invariance and self-intersection apply on these mixed spaces
\cite[Sections~1.8--1.9, 3.3 and~6.2--6.3]{Fulton}. For a principal
\(L\)-bundle \(W\to W/L\) one has the \emph{principal bundle rule}
\[
 \CH^L_{i+\dim L}(W)=\CH_i(W/L)
\]
by \cite[Proposition~8(a)]{EG}. Reducing modulo \(p\) gives the same rule
with coefficients in \(\mathbb F_p\).

Suppose that a direct factor \(C_p\) of \(L\) acts trivially on \(W\).
Then the equivariant Chow groups of \(W\) are obtained from those for the
complementary factor by adjoining a character class \(t\) with \(pt=0\).
Modulo \(p\) this class is a polynomial variable. To see this, use for
the factor \(C_p\) the sum of copies of a faithful character with the
origin removed. Its quotient by \(C_p\) is the complement of the zero
section of \(\mathcal O(-p)\) over projective space, and the projective
bundle formula and localization give the assertion. In a class of
dimension \(i\) the coefficient of \(t^\delta\) has dimension
\(i+\delta\).

Since \(\operatorname{char}k\ne p\) and \(\zeta\in k\), an elementary
abelian \(p\)-group is diagonalizable over \(k\). On a smooth scheme with
its action, the fixed locus is smooth, and the normal bundle of the fixed
locus splits by characters and has only nonzero weights. Its Euler class is the product of the corresponding nonzero
linear forms, with multiplicity, plus terms of positive codimension on
the fixed locus. The latter are nilpotent. Thus the Euler class is a
unit over the fraction field of the ring of polynomials over
\(\mathbb F_p\) in the character classes.

Set
\[
 X=\SB_h(B\otimes_k\Mat_p(k)),\qquad G=C_p\times C_p.
\]
On the coordinate space with basis \(e_i\), \(i\in\mathbb Z/p\), put
\(\Lambda e_i=\zeta^ie_i\) and \(\Sigma e_i=e_{i+1}\). The two
generators of \(G\) act on the matrix factor by conjugation by
\(\Lambda\) and \(\Sigma^{-1}\). These actions commute since \(\Lambda\)
and \(\Sigma\) commute up to a scalar. On the torus with coordinates
\(r,s\) the same generators multiply \(r\) and \(s\), respectively, by
\(\zeta\). Write \(u,v\) for the first Chern classes of the characters
by which \(G\) acts on \(r\) and \(s\). The quotient
\[
 M=(X\times\mathbb G_m^2)/G
   \longrightarrow\mathbb G_m^2,\qquad a=r^p,\quad b=s^p
\]
has generic fiber \(Y\): the matrix sections \(r\Sigma,s\Lambda\) are equivariant
and descend to generators with the relations of \(x,y\) in \(Q\).

\begin{proposition}\label{prop:quotient}
With integral coefficients or with coefficients in \(\mathbb F_p\),
the free quotient and restriction to the generic fiber give
isomorphisms
\[
 \frac{\CH_0^G(X)}
 {u\CH_1^G(X)+v\CH_1^G(X)}
 \ \simeq\ \CH_2(M)\ \simeq\ \CH_0(Y).
\]
\end{proposition}

\begin{proof}
The lines with coordinates \(r\) and \(s\) form an equivariant bundle of
rank two over \(X\), and the complement of its two coordinate zero
sections is \(X\times\mathbb G_m^2\). Removing these zero sections
successively gives the first isomorphism by homotopy invariance,
localization and the principal bundle rule: removing each one divides by
the image of multiplication by the corresponding first Chern class.

Restrict first to generic \(a\), then to generic \(b\). Each
restriction lowers dimension by one, and it is surjective because a
cycle on the generic fiber is the restriction of its closure. By
localization over open subsets of the punctured line, the kernel comes
from cycles in closed fibers. It suffices to show that these cycles have
class zero with integral coefficients.

Let \(c\) be a closed point of the punctured \(a\)-line with residue
field \(E=k(c)\), using \(c\) also for its coordinate in \(E^\times\). An
integral cycle \(Z\) in that fiber lifts to the same cycle on the
fiber of \(M_E\) over the distinguished \(E\)-point given by the
residue map. The finite
cover of \(M_E\) defined by \(a\lambda^p=c\) is the product of this
fiber with the punctured \(\lambda\)-line. Indeed \(r=r_0/\lambda\)
with \(r_0^p=c\) gives the identification before quotienting and
commutes with \(G\). On \(Z\times\mathbb G_m\) the divisor of
\(\lambda-1\) is the copy of \(Z\) at \(\lambda=1\). Pushing forward
along the cover and then to \(M\) gives \([Z]=0\), with coefficient one
since this copy projects isomorphically to \(Z\). Over \(k(a)\) the
same construction with \(s,b\) kills the remaining vertical cycles. So a
class in \(\CH_2(M)\) that vanishes on the generic fiber \(Y\) already
restricts to zero over \(k(a)\). It therefore lies in the kernel of the
first restriction, which was shown to be zero.
\end{proof}

\subsection{Curves from the free locus}

The relations in Proposition~\ref{prop:quotient} involve equivariant
classes of dimension one. The next lemma represents such classes by
curves, for \(G\) acting on \(X\) and for \(C_p\) acting on \(T^p\).

\begin{lemma}\label{lem:free-curves}
Let a finite constant group \(L\) act on a projective \(k\)-scheme
\(W\), and let \(W^\circ\) be its free locus. Modulo classes supported
on \({W\setminus W^\circ}\), the group \(\CH_1^L(W)\) is generated by
\(q_*[C]\) for equivariant maps \(q\colon C\to W\) from regular
projective curves, possibly disconnected, on which the action is free
on a dense open of every component.
\end{lemma}

\begin{proof}
By the principal bundle rule the classes in \(\CH_1^L(W^\circ)\) are
represented by curves on \(W^\circ/L\). For an integral curve there,
pull back its finite étale \(L\)-torsor, take the reduced closure of
the total space in \(W\), and normalize all components as a disjoint
union. The action lifts to this normalization \(C\), which is regular.
Over the regular dense part of the original curve the construction
gives the whole torsor. There, on the mixed spaces, \(q_*[C]\) is the
class that the principal bundle rule attaches to the curve, with
multiplicity one, also when the torsor is disconnected. The rest of the
curve is a finite set and supports no one-cycle, so \(q_*[C]\) restricts
to the class of the curve on \(W^\circ\). Localization gives the
assertion.
\end{proof}

From now on in this section equivariant Chow groups have coefficients
in \(\mathbb F_p\). On a free locus for a finite group, a sufficiently
high power of a character class kills each class, since ordinary Chow
groups of the quotient vanish in negative dimension.

\begin{lemma}\label{lem:cyclic-curves}
To verify \(\mathrm{(R)}\) it suffices to test the classes \(q_*[C]\)
for equivariant maps \(q\colon C\to T^p\) from regular projective
integral \(k\)-curves with faithful \(C_p\)-action. A closed point \(P\)
of the fixed scheme has trivial action on \(k(P)\), and we let
\(\zeta^{m_P}\) be the action of \(g\) on its tangent line
\((\mathfrak m_P/\mathfrak m_P^2)^\vee\). Then
\[
 t\,\mathcal R_t(q_*[C])
   =\sum_{P\in C^{C_p}}\frac{1}{m_P}\,
                  \frac{[k(P):k]}{p}
      \quad\text{in }\mathbb F_p,
\]
where the residue degrees are divided by \(p\) in \(\mathbb Z\).
\end{lemma}

\begin{proof}
The action off the diagonal is free. For the curves of
Lemma~\ref{lem:free-curves}, the action on an orbit of \(p\) components
permuted by \(C_p\) is free, so a power of \(t\) kills its class and it
contributes zero after inverting \(t\). On a component stable under
\(C_p\) the action is faithful, since it is free on a dense open.
The remaining classes come from the diagonal. For
\(j_*\sum_{\delta\ge0}t^\delta\gamma_\delta\) of dimension one,
self-intersection cancels the Euler class, and \(d_p\) kills every
\(\gamma_\delta\) since it has dimension \(1+\delta\).

On a stable component the fixed scheme consists of reduced points with
\(m_P\ne0\). Indeed, let an automorphism \(\sigma\) of order dividing \(p\) fix a
closed point \(P\), acting trivially on \(k(P)\) and on the tangent line.
Averaging gives a uniformizer \(\pi\) with \(\sigma\pi=\pi\). Then
\(N=\sigma-1\) maps \(\pi^i\widehat{\mathcal O}_{C,P}\) into
\(\pi^{i+1}\widehat{\mathcal O}_{C,P}\), and \((1+N)^p=1\) gives
\(N(p+\binom p2N+\dots+N^{p-1})=0\), where the second factor is a unit.
So \(N=0\), and \(\sigma\) is the identity on the component, contrary to generic
freeness. If instead \(g\) acts on the tangent line by \(\zeta^{m_P}\ne1\), the
uniformizer obtained by projecting to this eigenspace generates the ideal of
the fixed scheme at \(P\). After inverting \(t\), localization on the free complement
and self-intersection at the fixed points give
\[
 [C]=\sum_P(j_P)_*\frac{[P]}{m_Pt},
 \qquad j_P\colon P\longrightarrow C,
\]
where \(m_Pt\) is the Euler class of the tangent line. Each \(qj_P\)
factors through \(j\), so pulling back its pushforward along \(j\)
introduces the factor \(e(N_{T/T^p})\). Canceling it leaves the
pushforward of \(P\) to \(T\), of degree \([k(P):k]\), which is
divisible by \(p\). Applying \(d_p\) gives the formula.
\end{proof}

\subsection{Fixed schemes for the two characters}

The fixed scheme of \(G\) on \(X\) is the image of
\[
 i\colon T\longrightarrow X,\qquad I\longmapsto I\otimes_k\Mat_p(k).
\]
Over a splitting field of \(B\), an \(h\)-plane stable under
\(\Lambda,\Sigma\) is stable under all matrix units, since the spectral
projectors of \(\Lambda\) and powers of \(\Sigma\) generate them. The
plane is therefore the direct sum of copies of one \(h/p\)-plane, one in
each coordinate block. The same argument applies to subbundles over any
base. By descent, the fixed scheme is the image of \(i\) as a scheme.

Let \(H\subset G\) have order \(p\). Choose a generator of \(H\) and a
generator of a complement of \(H\) in \(G\), with matrix lifts
\[
 \Gamma_1=\Lambda^{c_1}\Sigma^{-c_1'},\qquad
 \Gamma_0=\Lambda^{c_0}\Sigma^{-c_0'}.
\]
They commute up to the primitive root of unity
\(\zeta^{c_1'c_0-c_1c_0'}\). The \(p\)-th power of \(\Gamma_1\) is one for
odd \(p\) and can be \(-1\) for \(p=2\). Since \(k\) contains \(\zeta\),
and \(\sqrt{-1}\) if \(p=2\), the eigenvalues of \(\Gamma_1\) lie in
\(k\). Conjugation by \(\Gamma_0\) permutes them transitively, so there are \(p\)
distinct eigenlines. The eigenprojectors give
\[
 X^H=\coprod_{\sum_id_i=h}\ \prod_i\SB_{d_i}(B),
 \qquad 0\le d_i\le h,
\]
where a factor with \(d_i=0\) or \(d_i=h\) is a point. Only the
component \(T^p\) with all \(d_i=h/p\) meets \(i(T)\), and there \(i\)
factors through \(j\). Labeling the eigenlines by the powers of
\(\Gamma_0^{-1}\) applied to any one of them gives the residual action
\((I_i)\mapsto(I_{i+1})\) on this component.

\begin{proof}[Proof of Proposition~\ref{prop:symbol}]
It remains to distinguish \(z_B\) and \(z_Q\). For
\(\alpha\in\CH_*^G(X)\) define
\[
 \mathcal R(\alpha)=d_p\left(\frac{i^*\alpha}{e(N_{T/X})}\right)
         \in\mathbb F_p(u,v).
\]
This functional is linear over \(\mathbb F_p[u,v]\) and extends to the
localization over \(\mathbb F_p(u,v)\). By linearity
and Proposition~\ref{prop:quotient}, \(\mathcal R\) induces a map on
\(\CH_0(Y;\mathbb F_p)\) if it vanishes on \(\CH_1^G(X)\).

First take a curve from Lemma~\ref{lem:free-curves} for \(G\). No
closed point of it lies in the fixed scheme of \(G\). At such a point \(G\)
would act on the tangent line by a character, faithfully by the argument
in the proof of Lemma~\ref{lem:cyclic-curves}, whereas \(C_p\times C_p\)
is not cyclic. So the complement of the free part is a finite set of
closed points, each in the fixed scheme of exactly one subgroup \(H\) of
order \(p\). For each \(H\), the group \(G/H\) acts freely on the reduced
scheme of these points, since an element fixing such a point and its
residue field would put the point in the fixed scheme of \(G\). On the
free part equivariant Chow groups vanish after extension to
\(\mathbb F_p(u,v)\). A nonzero character trivial on \(H\) acts there by the Chern
class of a line bundle on the zero-dimensional free quotient by \(G/H\),
hence by zero. By localization the equivariant Chow groups of the whole
curve vanish after extension to \(\mathbb F_p(u,v)\), so its pushforward
contributes zero to \(\mathcal R\).

The complement of the free locus of \(X\) is the union of the \(X^H\).
Off \(i(T)\) these schemes are disjoint. By localization every remaining
class is therefore a sum of classes pushed forward from the separate
\(X^H\) and a class pushed forward from \(i(T)\). The latter also comes
from some \(X^H\), since the inclusion of \(i(T)\) factors through a copy
of \(T^p\). Classes from components disjoint from \(i(T)\) give zero. For
the inclusion \(l\colon T^p\to X\) of the component \(T^p\) of any
\(X^H\), self-intersection and the normal sequence for \(i=lj\) give
\[
 \frac{i^*l_*\gamma}{e(N_{T/X})}
     =\frac{j^*\gamma}{e(N_{T/T^p})},
\]
after canceling the common factor \(j^*e(N_{T^p/X})\).

Split \(G\) as \(H\) times its chosen complement. Let \(w\) be the
class of a generator of the character group of \(H\), extended trivially
to the complement. Let \(t\) be the class of the character that is
trivial on \(H\) and takes the chosen generator of the complement to
\(\zeta\). Then \(t\) is a nonzero linear form in \(u,v\). Since \(H\) acts
trivially on \(T^p\), write \(\gamma=\sum_{\delta\ge0}w^\delta\gamma_\delta\), where
\(\gamma_\delta\) is a class of dimension \(1+\delta\), equivariant for the
complement, which acts on \(T^p\) by rotation. Apply \(\mathrm{(R)}\) to
\(t^\delta\gamma_\delta\), which has dimension one, and divide by \(t^\delta\) in
\(\mathbb F_p(u,v)\). This shows that each term contributes zero, and so
\(\mathcal R\) vanishes on \(\CH_1^G(X)\).

The induced map on \(\CH_0(Y;\mathbb F_p)\) takes \(z_B\) to one.
Indeed, for a zero-cycle \(\alpha\) on \(T\) the class \(i_*\alpha\)
descends to the image of \(\alpha\) under the map \(I\mapsto I\otimes_FQ\)
from \(T_F\), and self-intersection gives
\(\mathcal R(i_*\alpha)=d_p(\alpha)\). For \(z_Q\), let
\(J_i\subset\Mat_p(k)\) be the right ideal of the matrices with image in
\(ke_i\). The \(p\) ideals \(B\otimes_kJ_i\) form an orbit in \(X\) that
misses \(i(T)\), so \(\mathcal R\) takes its class to zero. The ideals
\(J_i\) descend to a cycle of degree \(p\) on \(\SB_1(Q)\), so this orbit
gives \(z_Q\).
Thus \(z_B-z_Q\) is nonzero even modulo \(p\).
Proposition~\ref{prop:transfer} shows that \(p\) kills it.
\end{proof}
\section{Rotation at odd primes}\label{sec:odd}

At an odd prime the fixed points in Lemma~\ref{lem:cyclic-curves}
give a weighted sum of branch degrees. When \(B\) stays division
over the function field of the quotient curve \(C/C_p\), a Kummer
generator of the cover \(C\to C/C_p\) gives a line in \(B\) over that
field. The branch sum
then measures the degree of the resulting map to \(\mathbb P(B)\)
modulo \(p\). This reduces the cyclic test to a question about
degrees of curves on a projective subvariety.

\begin{proposition}\label{prop:odd}
Let \(p\) be odd, \(m\ge2\), \(h=p^m\), and let \(k_0'\) be a field
containing a primitive \(p\)-th root of unity \(\zeta\). Choose a
faithful embedding
\[
 H=\GL_h/\mu_p\ \subset\ \GL_w
\]
over \(k_0'\). Put \(k=k_0'(\GL_w/H)\) and let \(B\) be the twist of
\(\Mat_h\) by conjugation under the generic right \(H\)-torsor of
\(\GL_w\to\GL_w/H\). Then \(B\) is division of degree \(h\) and period
\(p\). The algebra \(D\) of Section~\ref{sec:symbol} is division of
degree \(ph\) and period \(p\), and \(z_B-z_Q\) has order \(p\) in
\(A_0(Y_h(D))\).
\end{proposition}

\subsection{The branch sum}

Let \(p\) be odd and let \(B/k\) be any algebra as in Section~\ref{sec:symbol}.
Let \(Z_B\subset\mathbb P(B)\) be the closure of the locus of lines
whose geometric representatives \(b\) have nonzero scalar \(b^p\)
and reduced characteristic polynomial
\[
 (s^p-b^p)^{h/p}.
\]
These conditions are unchanged by scaling \(b\). On the closure
\(b^p\) is still scalar but can vanish.

\begin{proposition}\label{prop:branch-degree}
If every integral \(k\)-curve in \(Z_B\) has hyperplane degree
divisible by \(p\), then \(B\) satisfies the cyclic test
\(\mathrm{(R)}\) of Section~\ref{sec:symbol}.
\end{proposition}

\begin{proof}
Take \(q\colon C\to T^p\) as in Lemma~\ref{lem:cyclic-curves}.
Projection gives a map \(C\to T\). Let \(U=C/C_p\) and put
\(K=k(U)\), \(E=k(C)\). The quotient is a regular projective
integral curve. The
cyclic extension \(E/K\) has degree \(p\), prime to the characteristic. Kummer theory gives
\[
 E=K(x),\qquad g^*x=\zeta x,\qquad x^p=f\in K^\times.
\]
The points of the fixed scheme on \(C\) are precisely those with
nontrivial inertia. For a point \(P\) over \(S\) the inertia group has
order \(e_P[k(P):k(S)]_i\), where \(e_P\) is the ramification index and the
inseparable degree \([k(P):k(S)]_i\) is a power of the characteristic. As
\(p\) is prime to it, the inertia is nontrivial exactly when \(e_P=p\), and
then \(k(P)=k(S)\). So over each branch point \(S\) there is one such
point \(P\), totally and tamely ramified with \(k(P)=k(S)\). This also
holds if \(g\) acts nontrivially on the constant field, when there are
no fixed points and no branch points.

For a uniformizer \(\pi\) at \(P\) the action is
\(g^*\pi\equiv\zeta^{m_P}\pi\pmod{\pi^2}\). As \(g\) fixes the
residue field, comparing initial terms of \(g^*x\) and \(\zeta x\)
gives
\[
 m_P v_P(x)\equiv1\pmod p,\qquad v_P(x)=v_S(f).
\]
The second equality uses total ramification. Thus
Lemma~\ref{lem:cyclic-curves} gives
\[
 t\,\mathcal R_t(q_*[C])
   =\sum_{S\ \mathrm{branched}} v_S(f)\,\frac{[k(S):k]}{p}
      \quad\text{in }\mathbb F_p.
\]
The branch degrees are divisible by \(p\) because \(P\) maps to
\(T\). At every unramified \(S\) the equality \(x^p=f\) implies
\(p\mid v_S(f)\).

If \(\ind B_K<h\), then \(\ind B_K\mid h/p\) and a \(K\)-point
of \(T\) extends to \(U\to T\) by properness. So every closed
point of \(U\) has degree divisible by \(p\), since
\(\deg\CH_0(T)=p\mathbb Z\) by Proposition~\ref{prop:degree}. Dividing the
identity \(\deg\operatorname{div}(f)=0\) by \(p\) shows that the sum is
zero, since the unramified terms then vanish modulo \(p\).

Suppose instead that \(A=B_K\) is division. The map \(C\to T\)
gives \(\ind A_E\mid h/p\), and \(h\mid p\,\ind A_E\) forces
equality. A simple right \(A_E\)-module has \(E\)-dimension
\(h^2/p\), hence \(K\)-dimension \(h^2\). It has rank one over
\(A\). The central action embeds \(E\) into the endomorphism
algebra of this right \(A\)-module, identified with \(A\) by left
multiplication.

In this embedding the reduced characteristic polynomial of \(x\)
is \({(s^p-f)^{h/p}}\), since the irreducible polynomial \(s^p-f\)
forces equal multiplicities of the conjugates. The line of \(x\)
therefore extends by properness to a map \(\phi\colon U\to Z_B\).
Locally write \(x=\lambda b\) with \(b\) a generator of the
tautological line subbundle pulled back to \(U\). By density,
\(b^p\) is scalar everywhere. These scalars describe a nonzero
section of \(\phi^*\mathcal O(p)\) whose order at \(S\) is
\[
 n_S=v_S(f)-p\,v_S(\lambda).
\]
At a zero the generator \(b\) specializes to a nonzero nilpotent
of \(B_{k(S)}\), since the line is a subbundle. This forces the
index to drop, so that \(T\) has a \(k(S)\)-point, and
\(\deg\CH_0(T)=p\mathbb Z\) gives \(p\mid[k(S):k]\).

At an unramified zero both \(n_S\) and the residue degree are thus
divisible by \(p\). At a branch point \(n_S-v_S(f)\) and the
residue degree are divisible by \(p\) as well. Consequently, modulo
\(p\) the branch sum equals
\[
 \frac{1}{p}\sum_S n_S[k(S):k]
       =\deg\phi^*\mathcal O(1).
\]
For a constant map the pullback line bundle is trivial. Otherwise
this degree is the hyperplane degree of the integral image times
the degree of \(U\) over that image. It vanishes modulo \(p\)
by hypothesis, which proves \(\mathrm{(R)}\).
\end{proof}

\subsection{Division for the generic torsor}

Return to the \(H\)-torsor of Proposition~\ref{prop:odd}. The central
extension of \(\PGL_h\) by \(\mathbb G_m\) with middle group \(H\)
is the pushout, along \(z\mapsto z^p\), of the central extension with
middle group \(\GL_h\). Indeed this map identifies the new kernel
\(\mathbb G_m/\mu_p\) with \(\mathbb G_m\). The obstruction to
lifting a \(\PGL_h\)-torsor to \(H\) is therefore \(p\) times its
Brauer class. In particular \(p[B]=0\).

It is known that \(B\) is division. This follows from the index theorem of Karpenko and Merkurjev
\cite[Theorem~4.4]{KM}, applied to the extraspecial group of order
\(p^{2m+1}\) and exponent \(p\), which gives a division algebra of degree
\(h\) admitting such a lift. For convenience we include a direct
argument. Take
\[
 J=k_0'(u_1,v_1,\ldots,u_m,v_m),\qquad
 B'=\bigotimes_{i=1}^m(u_i,v_i)_p
\]
in independent variables. In the Laurent ring the \(2m\) generators
of the symbols have as multidegrees the coordinate vectors divided
by \(p\). Ordered monomials in these generators with exponents
between \(0\) and \(p-1\), multiplied by Laurent monomials in the
parameters, have distinct multidegrees. As in Section~\ref{sec:symbol},
the lexicographically least terms of two nonzero elements have a nonzero
product. Thus \(B'\) is division, as is well known, and \(p[B']=0\)
by the symbol presentation.

Let \(\mathcal P\) be a lifted right \(H\)-torsor for \(B'\) over
\(J\). The space of maps \(f\colon\mathcal P\to\GL_w\) satisfying
\(f(zc)=f(z)c\) for \(c\in H\) is a left \(\GL_w\)-torsor.
After splitting \(\mathcal P\), evaluation at a point \(z\) identifies the space
with \(\GL_w\), and a change of point acts by right translation.
Hilbert 90 makes this torsor trivial, so its function field \(L\)
is purely transcendental over \(J\). The map \(f\mapsto f(z)H\)
is independent of \(z\) and dominant, as it becomes the quotient
projection after splitting. This embeds \(k\) into \(L\). Over
\(L\) the tautological map identifies \(\mathcal P_L\) with the
pullback of the generic torsor, since it is an equivariant map between
right torsors. Thus \(B_L\simeq B'_L\).

An ideal witnessing an index drop for \(B'\) over \(L\) would spread
to a nonempty open of affine space over \(J\) and specialize at a
\(J\)-point, since \(J\) is infinite. Hence \(B_L\) is division,
so \(B\) is division and has period exactly \(p\).

\subsection{Interpolation at the weight lines}

It remains to show that every integral \(k\)-curve in \(Z_B\) has degree
divisible by \(p\). Write
\(\mathcal M=\Mat_h(k_0')\) and let \(Z\subset\mathbb P(\mathcal M)\)
be defined as \(Z_B\) is, with \(\mathcal M\) in place of \(B\). The computation takes place in
equivariant Chow groups with coefficients in \(\mathbb F_p\). It
expresses the degree as a sum over a symplectic vector space, and
invariance under the stabilizer of a single vector restricts the terms
that can contribute.

Put
\[
 V=\mathbb F_p^m\oplus\mathbb F_p^m,\qquad
 \langle(a,b),(c,d)\rangle=b\cdot c-a\cdot d.
\]
For \(v=(a,b)\) define \(M_v\) on the basis indexed by
\(i\in\mathbb F_p^m\) by \(M_v e_i=\zeta^{b\cdot i}e_{i+a}\).
For \(u=(c,d)\) the product and commutator are
\[
 M_vM_u=\zeta^{b\cdot c}M_{v+u},\quad
 M_vM_uM_v^{-1}M_u^{-1}=\zeta^{\langle v,u\rangle}.
\]
The images of these matrices form a subgroup \(\mathcal A\simeq V\)
of \(H\). The \(M_v\) form a basis of \(\mathcal M\) of weight
vectors for conjugation by \(\mathcal A\), with distinct weights. We
identify \(v\) with the weight of \(M_v\), which is the character
\(u\mapsto\zeta^{\langle u,v\rangle}\). Thus the equivariant Chow ring
of a point is
\[
 R=\CH_{\mathcal A}^*(\Spec k_0';\mathbb F_p)
     =\operatorname{Sym}_{\mathbb F_p}(V)
\]
by the calculation for trivial cyclic factors in
Section~\ref{sec:symbol}.

The normalizer of \(\mathcal A\) in \(H\) induces every symplectic
transformation of \(V\). Indeed, \(M_v^p=1\) for every \(v\), by the
product formula and oddness of \(p\). The algebra
\(\mathcal M\) is presented by the matrices \(M_v\) for a symplectic
basis, with the relations that give their \(p\)-th powers and commutators.
Indeed, by these relations the ordered monomials with exponents below
\(p\) span, and in \(\mathcal M\) these monomials form a basis. A
symplectic transformation of the basis preserves the relations, so it
gives an automorphism of \(\mathcal M\), which is inner by
Skolem--Noether. The resulting conjugation acts
on \(\mathcal A\) by the prescribed transformation.

Set \(q=p^{2m-1}\), \(d=(p-1)q\) and, for \(v\ne0\),
\[
 E_v=\prod_{\langle v,u\rangle\ne0} u\in R .
\]

\begin{lemma}\label{lem:weight-degree}
Let \(B\) be the algebra of Proposition~\ref{prop:odd}. For any integral
\(k\)-curve in \(Z_B\) its degree modulo \(p\) is given by
\[
 \sum_{v\ne0}\frac{(-v)f_v}{E_v}\ \in\ \operatorname{Frac}(R)
\]
for a family of homogeneous polynomials \(f_v\in R\) of degree
\(d-1\) with \(f_{\sigma v}=\sigma f_v\) for every
\(\sigma\in\operatorname{Sp}(V)\).
\end{lemma}

\begin{proof}
Take the closure of the curve in the associated family
\({\GL_w\times^H Z}\) over \(\GL_w/H\). Its dimension is
\(1+w^2-\dim H\). The principal bundle rule puts its class in
equivariant dimension \(1+w^2\) on \(\GL_w\times Z\). Here the
action of \(c\in H\) is \(c\cdot(g,z)=(gc^{-1},cz)\).
Localization from \(\Mat_w\times Z\) and homotopy
invariance give a lift \(\alpha\in\CH_1^H(Z)\).
Let \(\eta=c_1(\mathcal O(1))\) for the projective space of lines.
The pushforward of \(\eta\alpha\) to a point is a scalar in
\(\mathbb F_p\). Restricting to the associated family and then
to its generic fiber identifies this scalar with the degree of
the curve modulo \(p\), by compatibility of proper pushforward
with flat restriction. Its value is unchanged on restricting
from \(H\) to \(\mathcal A\).

The \(\mathcal A\)-fixed points of \(\mathbb P(\mathcal M)\)
are the weight lines \([M_v]\). The scalar line misses \(Z\),
since its characteristic polynomial has only one distinct root
and the prescribed polynomial identity persists on the closure.
Every other weight line lies in the open locus defining \(Z\).
Indeed, conjugation multiplies \(M_v\) by a primitive \(p\)-th
root of unity for a suitable conjugating matrix, which forces equal
multiplicities of its eigenvalues.

This open locus is smooth of dimension \(d\). Normalizing one
eigenvalue to one gives an étale cover, locally obtained by taking
a \(p\)-th root of a unit. The ordered eigenprojectors identify
the cover with \(\GL_h/(\GL_{h/p})^p\), of dimension
\(h^2-p(h/p)^2=d\). At \([M_v]\) the derivative of conjugation
in the direction \(M_u\) is represented by
\({M_uM_v-M_vM_u}\). This is a nonzero multiple of \(M_{v+u}\)
precisely when \(\langle v,u\rangle\ne0\). The corresponding tangent vector
has weight \(u\), since the source line in the tangent Hom space
has weight \(v\). There are \(d\) such independent directions,
so they span the tangent space of \(Z\).
The restriction of \(\alpha\) at this smooth point is therefore
a class \(f_v\in R\) of degree \(d-1\). Since \(\alpha\) comes
from \(H\), its restriction to \(\mathcal A\) is invariant under
the simultaneous action of the normalizer on \(Z\) and on
\(R\). Evaluation at the weight lines gives
\(f_{\sigma v}=\sigma f_v\).

Push \(\eta\alpha\) into \(\mathbb P(\mathcal M)\). By the
projective bundle formula \cite[Section~3.3]{Fulton}, integration
takes the coefficient of \(\eta^{h^2-1}\) after reduction modulo
\(\prod_{v\in V}(\eta+v)\). Over \(\operatorname{Frac}(R)\)
the nodes \(-v\) are distinct. Interpolation takes this coefficient
by summing the values at \(-v\) divided by
\(\prod_{u\ne v}(u-v)\). The value at zero vanishes since the scalar
line misses \(Z\). At \(v\ne0\)
the value is \((-v)f_v\) times the Euler class of the normal space
of \(Z\) in \(\mathbb P(\mathcal M)\), by self-intersection on the
smooth open. The denominator
is the product of the weights of the tangent space of
\(\mathbb P(\mathcal M)\) at \([M_v]\). Canceling the normal factor leaves
the product of the weights of the tangent space of \(Z\), which is
\(E_v\).
\end{proof}

\subsection{Cancellation of the possible poles}

\begin{lemma}\label{lem:poles}
For a homogeneous family \(g_v\in R\), \(v\ne0\), equivariant
under \(\operatorname{Sp}(V)\), the sum
\[
 \sum_{v\ne0}\frac{g_v}{E_v}
\]
belongs to \(R\). If the common degree is less than \(d\), it is
zero.
\end{lemma}

\begin{proof}
Every possible pole is at a linear factor \(u\in V\setminus\{0\}\).
In the local ring \(R_{(u)}\), a denominator is a nonunit precisely
for \(\langle v,u\rangle\ne0\). It then has order \(p-1\), from
the nonzero multiples of \(u\). The indices \(v\) with
\(\langle v,u\rangle\ne0\) form orbits of length \(p\) under the
transvection
\(\tau v=v+\langle v,u\rangle u\). Multiplying one orbit sum by
\(u^{p-1}\) gives
\[
 \sum_{i=0}^{p-1}\tau^i\left(u^{p-1}\frac{g_v}{E_v}\right)
   =(\tau-1)^{p-1}\left(u^{p-1}\frac{g_v}{E_v}\right)
\]
in characteristic \(p\). The argument of the operator is regular
in \(R_{(u)}\). Since \(\tau\) fixes \(u\) and acts trivially
modulo \(u\), each application of \(\tau-1\) raises the order
by at least one. The displayed expression is divisible by
\(u^{p-1}\), so the orbit sum has no pole. This holds for every
\(u\), so the sum lies in \(R\). Its degree is the common degree minus
\(d\), and a homogeneous polynomial of negative degree vanishes.
\end{proof}

\subsection{The pointwise stabilizer and the degree}

\begin{proof}[Proof of Proposition~\ref{prop:odd}]
Division and period for \(B\) were proved above. To apply
Proposition~\ref{prop:branch-degree}, take the family \(f_v\)
of Lemma~\ref{lem:weight-degree}. Fix \(x\ne0\) and a symplectic
basis \((x_j,y_j)_{1\le j\le m}\) with \(x_1=x\). Transitivity
on nonzero vectors identifies equivariant families with their
values at \(x\) in the invariant ring \(R^{\operatorname{Sp}(V)_x}\).
By the sum for a homogeneous element
\(\psi\) of this ring we mean the sum of Lemma~\ref{lem:poles} for the
equivariant family with \(g_x=\psi\). By
Lemma~\ref{lem:weight-degree}, minus the degree of the curve modulo \(p\)
is the sum for \(xf_x\), and it suffices to show that this sum vanishes.

Any term of \(xf_x\) containing a positive-degree invariant of the
full symplectic group as a factor in this invariant ring contributes
zero. Indeed the global invariant factors out of the sum and the
remaining family has degree below \(d\), so
Lemma~\ref{lem:poles} applies.

Use the pointwise stabilizer theorem of Chen, Shank and Wehlau
\cite[Notation~5.3 and Theorem~5.4]{CSW}. With field size \(p\),
half-dimension \(m\) and their parameter \(k=1\), the generators
of \(R^{\operatorname{Sp}(V)_x}\) are \(x\), the global invariants
\[
 \xi_i=\sum_{j=1}^m(x_jy_j^{p^i}-y_jx_j^{p^i}),
 \qquad 1\le i\le 2m-1,
\]
and \(P(y_1)\) and the coefficients \(C_i\) in
\[
 P(s)=\prod_{u\in x^\perp}(s-u)
     =s^q+\sum_{i=0}^{2m-2}C_i s^{p^i}.
\]
Here symplectic duality identifies the character module with the
natural module. The pointwise stabilizer fixes \(x_1\), and the
subspace in the product omits its partner \(y_1\), giving exactly
\(x^\perp\). All the basis elements except \(y_1\) are roots of
\(P\). Hence
\[
 \begin{aligned}
 xP(y_1)
   &=\sum_j\bigl(x_jP(y_j)-y_jP(x_j)\bigr)\\
   &=\xi_{2m-1}+\sum_{i=1}^{2m-2} C_i\xi_i .
 \end{aligned}
\]
The term with \(i=0\) is absent because it is
\(C_0\sum_j(x_jy_j-y_jx_j)=0\).
Expand \(f_x\) in the generators and then multiply by \(x\). A term that
involves \(P(y_1)\) then contains the factor \(xP(y_1)\), which by this
identity is a combination of global invariants with coefficients in
\(R^{\operatorname{Sp}(V)_x}\). So it contributes zero
as well.

The remaining monomials of degree \(d\) have the form
\[
 x^b\prod_{i=0}^{2m-2} C_i^{a_i},\qquad b>0.
\]
Each \(C_i\) has degree \(q-p^i\ge d/p\). Thus for
\(a=\sum_i a_i\) the degree equation gives
\[
 a\le p-1,\qquad b=(p-1-a)q+\sum_i a_i p^i.
\]
By Lemma~\ref{lem:poles} the sum for each such monomial is a scalar,
so it can be evaluated at any point where no denominator vanishes.

Identify \(V\) by a symplectic isometry with the additive space of
\(\mathbb F_{p^{2m}}\) with form
\[
 \langle r,s\rangle=\Tr(c_r s),\qquad
 c_r=\lambda r^{p^m},\qquad \lambda^{p^m}=-\lambda\ne0,
\]
where \(\Tr\) is the trace to \(\mathbb F_p\). A nonzero element of
trace zero over \(\mathbb F_{p^m}\) gives such a \(\lambda\). The form
is alternating, since \(r^{p^m+1}\) lies in \(\mathbb F_{p^m}\) and
\(\lambda\) has trace zero over that field. It is nondegenerate by trace
duality, so symplectic
bases give the required isometry. Evaluate \(R\) by sending every
linear form \(v\in V\) to its image \(r\) in this field. No nonzero
weight vanishes.

At the vector represented by \(r\ne0\), the transported polynomial
\(P\) evaluates to the monic polynomial
\[
 c_r^{-q}\Tr(c_r s)
    =c_r^{-q}\sum_{i=0}^{2m-1}(c_r s)^{p^i}
\]
since its roots are the elements \(s\) with
\(\langle r,s\rangle=\Tr(c_rs)=0\). Thus \(C_i\) evaluates to
\(c_r^{p^i-q}\). For each nonzero value in \(\mathbb F_p\),
multiplication by \(c_r\) maps the \(q\) elements \(s\) for which
\(\Tr(c_rs)\) has this value onto the elements with this trace. So the
product of these \(s\) is a fixed nonzero constant times \(c_r^{-q}\).
Consequently \(E_v\) evaluates
to a fixed nonzero constant times \(c_r^{-d}\). The degree equation
now makes the sum a constant multiple of
\[
 \sum_{r\ne0}(r c_r)^b
   =\lambda^b\sum_{r\ne0}r^{(1+p^m)b}.
\]
This vanishes unless \(p^{2m}-1\) divides \((1+p^m)b\), equivalently
unless \(p^m-1\) divides \(b\). But \(b\) is the sum of exactly
\(p-1\) powers of \(p\), with repetitions. Reducing their exponents
modulo \(m\) gives a representative of \(b\) modulo \(p^m-1\) between
\(1\) and \((p-1)p^{m-1}\). The latter is strictly less than
\(p^m-1\) since \(m\ge2\). So \(p^m-1\) does not divide \(b\), and the sum
is zero.

Every term in the degree calculation thus vanishes. All integral
curves in \(Z_B\) have degree divisible by \(p\), so
Proposition~\ref{prop:branch-degree} gives \(\mathrm{(R)}\).
Proposition~\ref{prop:symbol} gives division of \(D\) of degree \(ph\)
and exact order \(p\) for \(z_B-z_Q\). Both summands of
\([D]=[B_F]+[Q]\) are killed by \(p\), and division excludes
period one. Hence \(D\) has period \(p\).
\end{proof}
\section{The swap at two}\label{sec:two}

For \(p=2\) the nontrivial tangent character at a ramification point
has weight one. The cyclic test therefore counts fixed points, with
their residue degrees, and divides by two. The eigensheaves of the
double cover express this number modulo two as an Euler characteristic,
and an incidence of lines detects its parity.

Use the notation of Section~\ref{sec:symbol} with \(p=2\) and
\(h=2^m\), \(m\ge2\), and put \(q=h/2\). Thus \(B/k\) is division of
degree \(h\), \(T=\SB_q(B)\), and \(\sqrt{-1}\in k\). Write
\(P=\SB_1(B)\). The \emph{split degree} of a class in \(\CH_q(P)\) is
defined to be the
coefficient of a linear \(q\)-plane after extension to an algebraic
closure of \(k\).

\begin{lemma}\label{lem:parity}
If every class in \(\CH_q(P)\) has split degree divisible by \(h\),
then \(B\) satisfies the cyclic test \(\mathrm{(R)}\) of
Section~\ref{sec:symbol}.
\end{lemma}

\begin{proof}
We first show that every regular projective curve \(C\) with a map to
\(T\) has \(\chi(C,\mathcal O_C)\) even. Pull the universal right
ideal on \(T\) back to a bundle \(I\) on \(C\). Let \(k'/k\) be a finite
separable extension that splits \(B\). Over \(k'\) the curve stays regular,
and \(I\) is the direct sum of \(h\) copies of the tautological
subbundle \(V\) of rank \(q\) pulled back from the split Grassmannian.
Set \(d=\deg(\det V^*)\) over \(k'\).

The incidence of ideals of reduced dimension one contained in the
given ideal has relative dimension \(q-1\) over \(C\). Push its
fundamental class to \(P\). After splitting, the incidence becomes the
bundle of lines in \(V\), and the map to projective space pulls the
hyperplane bundle back to \(\mathcal O_{\mathbb P(V)}(1)\). By the
projective bundle formula, the integral of the \(q\)-th power of the first
Chern class of this bundle is \(\deg c_1(V^*)=d\). This integral is the
split degree of the pushforward to \(P\). Thus \(h\mid d\) by hypothesis,
also when the image has smaller dimension and the pushforward is zero.

Each cohomology group of \(I\) is a finite right \(B\)-module, so its
dimension over \(k\) is a multiple of \(h^2\). On the other hand, base
change to \(k'\) and Riemann--Roch on \(C_{k'}\) give
\[
 \chi(C,I)=h\bigl(q\chi(C,\mathcal O_C)-d\bigr).
\]
Since \(h\mid d\), it follows that \(h\mid q\chi(C,\mathcal O_C)\). As
\(h=2q\), this is the claim.

For the cyclic test take a curve with involution as in
Lemma~\ref{lem:cyclic-curves}, with an equivariant map \(f\) to
\(T^2\), on which the involution is the swap of the factors. Let
\(\pi\colon C\to U=C/C_2\) be the quotient and let \(\Delta\) be the fixed
divisor on \(C\). Since each weight is one, that lemma gives
\(t\,\mathcal R_t(f_*[C])=\deg(\Delta)/2\bmod2\). As \(2\) is invertible,
\(\pi_*\mathcal O_C=\mathcal O_U\oplus L\), where the eigensheaf \(L\) of
\(-1\) is invertible. Multiplication maps \(L^{\otimes2}\) into
\(\mathcal O_U\), isomorphically where \(\pi\) is étale. At the image
\(S\) of a point \(P\) of \(\Delta\), a uniformizer at \(P\) on which the
involution acts by \(-1\) generates \(L\), and its square is a
uniformizer at \(S\). Here \(k(S)=k(P)\) by the count of inertia in the
proof of Proposition~\ref{prop:branch-degree}, which holds for every \(p\)
prime to the characteristic. Hence
\(\deg L=-\deg(\Delta)/2\), and Riemann--Roch on \(U\) gives
\[
 \deg(\Delta)/2=2\chi(U,\mathcal O_U)-\chi(C,\mathcal O_C).
\]
The first part of the proof, applied to \(C\)
with a projection \(T^2\to T\), shows that \(\chi(C,\mathcal O_C)\) is
even. So \(\deg(\Delta)/2\) is even, which gives \(\mathrm{(R)}\).
\end{proof}

\begin{proposition}\label{prop:two}
Let \(k_0'\) be an infinite field of characteristic different from \(2\)
containing \(\sqrt{-1}\), and let \(m\ge2\), \(h=2^m\). There are a finitely generated extension \(k/k_0'\) and a
central division algebra \(B/k\) of degree \(h\), of period two if
\(m\ge3\) and of period four if \(m=2\), such that the algebra \(D\) of
Section~\ref{sec:symbol} is division of degree \(2h\), has the same
period as \(B\), and \(z_B-z_Q\) has order two in \(A_0(Y_h(D))\).
\end{proposition}

\begin{proof}
\emph{The case \(m\ge3\).} Let \(V_0/L\) be the algebra generated by two
generic \(h\) by \(h\) matrices, over the field \(L\) of invariants of
simultaneous conjugation over \(k_0'\), and set
\[
       k=L(\SB_1(V_0^{\otimes 2})),\qquad B=(V_0)_k .
\]
The algebra \(V_0\) is the generic division algebra of degree \(h\), in
the invariant field description of \cite[Section~5]{ABGV}, so it has
index \(h\). In the index formula of
\cite[Lemma~2.3]{GM}, take the auxiliary algebra to be the ground
field and the power to be \(h/2\). It shows that \(V_0^{\otimes h/2}\)
has index two, so
the period of \(V_0\) divides \(h\) but not \(h/2\), and equals \(h\).

The extension to \(k\) splits the tensor square and preserves the
index \(h\) \cite[Example~4.12]{KF}. Indeed, Schofield and Van den
Bergh \cite[Theorem~2.1]{IR} give this index over the function field
of the ordinary Severi--Brauer variety of the division representative
of the square. That variety and \(\SB_1(V_0^{\otimes2})\) each split
over the function field of the other, so the function field of their
product is purely transcendental over both function fields and the two
indices agree. Thus \(B\) is division of period two.

The condition of Lemma~\ref{lem:parity} concerns codimension
\(i={h-1-q}=q-1\) on \(P\). Karpenko determined the degrees of cycles on
this variety by another argument \cite[Proposition~1.3 and proof of
Theorem~3.1]{KP}, with the same result as the computation below. Write \(z=[\mathcal O(-1)]\) in the split
Grothendieck ring \(\mathbb Z[z]/(z-1)^h\). Since \(V_0\) has equal
index and period and \(k\) is the function field of the Severi--Brauer
variety of its tensor square, Karpenko's comparison
\cite[Corollary~3.6 and Theorem~3.7]{KF} identifies the gamma and
topological filtrations on \(K_0(P)\). The indices of \(B\) and
\(B^{\otimes 2}\) are \(2^m\) and \(1\). By
\cite[Proposition~4.1]{KF} the image of the \(i\)-th gamma filtration
in the split ring is generated additively by
\[
 \frac{2^m}{\gcd(b_1,2^m)}
           (z-1)^{b_1}(z^2-1)^{c_1},
 \qquad b_1,c_1\ge0,\quad b_1+c_1\ge i .
\]
The natural map from \(\CH^i(P)\) onto the associated graded of the
topological filtration \cite[proof of Proposition~2.10]{KF} commutes
with field extension. On split
projective space the class of a linear subspace maps to \((1-z)^i\)
modulo the next filtration, by its Koszul resolution. So the
coefficient of \((z-1)^i\), up to sign, gives the split degree.

For \(b_1+c_1>i\) the coefficient is zero. For \(b_1+c_1=i\) it equals
\(2^{c_1}2^m/\gcd(b_1,2^m)\). Write \(v_2\)
for the \(2\)-adic valuation. If \(b_1=0\) the coefficient has valuation
\(i=2^{m-1}-1\ge m\). Otherwise
\[
 v_2(b_1)=v_2(q-1-c_1)=v_2(1+c_1)\le c_1,
\]
since \(0<1+c_1<q\), and the valuation \(c_1+m-v_2(b_1)\) is at least
\(m\). Thus all split degrees are divisible by \(h\).

\emph{The case \(m=2\).} Let \(k=k_0'(u,v)\) with \(u,v\) independent
and let \(B=(u,v)_4\) be the quartic symbol. The field
\(M=k(\sqrt[4]{u})=k_0'(\sqrt[4]{u})(v)\) is cyclic of degree four
over \(k\). All four conjugates of an element of \(M^\times\) have the same
\(v\)-adic order, since the Galois group acts on the constant field
\(k_0'(\sqrt[4]{u})\) and fixes \(v\). Every norm from \(M\) therefore
has \(v\)-adic order
divisible by four, and the class of \(v\) modulo norms has order four.
By the cyclic algebra criterion \(B\) has period four, so it is
division of degree four. Here \(P\) is a threefold and
\(\CH_q(P)=\CH_2(P)\) consists of classes of divisors. Their split
degrees form the subgroup of \(\mathbb Z\) generated by the period
\cite[Lemma~1.2]{KP}, so they are divisible by \(h=4\).

In both cases Lemma~\ref{lem:parity} and Proposition~\ref{prop:symbol}
show that \(D\) is division of degree \(2h\) and that \(z_B-z_Q\) has
order two. The period of \(B\) does not change over the purely
transcendental extension \(F/k\). If it is two, \(D\) has period
dividing two, and not one since it is division. If it is four, then
\(4[D]=0\) and \(2[D]=2[B_F]\ne0\).
\end{proof}
\section{Independent partitions of eigenlines}\label{sec:partitions}

Sections~\ref{sec:odd} and~\ref{sec:two} give division algebras of
degree \(ph\) with a nonzero degree kernel on \(Y_h\). We now raise
the degree to \(p^n\) at the same \(h\) and the same period, and
represent a nonzero class as the difference of the classes of two
subfields. In this section \(B\)
denotes the algebra of degree \(ph\) from which the construction
starts, which in the applications is the whole tensor product of
Section~\ref{sec:symbol}. Other letters change meaning with it. In particular \(S\) is
again the spectral class of Proposition~\ref{prop:degree}, \(T\), also with
indices, is a subfield, \(X\) is a scheme of partitions of
eigenlines, and \(G=(C_p)^q\) with \(q=n-m-1\).

\begin{proposition}\label{prop:propagation}
Let \(h=p^m\) with \(m\ge2\), and let \(B\) be a central division
algebra of degree \(ph\) and period \(e\) over a field \(k\), with
\(A_0(Y_h(B))\ne0\). For every \(n>m\) there are a finitely generated
extension \(K/k\), a central division algebra \(D/K\) of degree
\(p^n\) and period \(e\), and two subfields \(T_1,T_2\subset D\) of
degree \(p^{n-m}\) with \(z_{T_1}\ne z_{T_2}\) in \(\CH_0(Y_h(D))\).
\end{proposition}

The transfer through a Galois extension of degree divisible by \(p\)
kills every class of the degree kernel that is restricted from the base
field. To
obtain nonzero transfers, the construction gives each Galois conjugate
of a class its own partition of eigenlines. Forgetting one partition then
distinguishes that conjugate from all the others.

\subsection{A class with zero transfer}

Let \(U\) be the open subset of the affine space of \(B\) where the
reduced characteristic polynomial has distinct roots. Let \(X\to U\)
be the cover that parametrizes unordered partitions of the \(ph\) geometric eigenlines into
\(p\) blocks of size \(h\). This is the partition construction of
C-Ramachandran and Hogadi \cite[Lemmas~7.5 and~7.7]{CH}, applied to
the étale algebra generated by the universal element of \(U\). The
cover \(X\to U\) is finite étale of degree
\[
 d=\frac{(ph)!}{(h!)^p\,p!}.
\]
For the \(p\)-adic valuation \(v_p\), Legendre's formula gives
\(v_p((ph)!)-pv_p(h!)=1=v_p(p!)\), so
\(p\nmid d\). The scheme \(X\) is geometrically integral. Indeed it is
smooth, and over an algebraic closure an ordered basis and a tuple of
distinct eigenvalues give a point of \(X\) by grouping consecutive
sets of \(h\) basis vectors. This parametrizes all geometric points
by an irreducible variety.

Over \(k(X)\) the sums of the spectral projectors in the blocks are
the geometric primitive idempotents of an étale subalgebra
\(T\subset B_{k(X)}\) of degree \(p\), each of reduced rank \(h\).
Since \(k(X)\) has degree prime to \(p\) over a purely transcendental
extension of \(k\), the algebra \(B_{k(X)}\) is division and \(T\) is
a field. We also write \(S\) for the scalar extensions of the spectral class.
Here
\(b_0=\binom{ph-1}{h-1}\) is prime to \(p\) and \(\deg S=pb_0\).

\begin{lemma}\label{lem:marked-class}
Let \(B\) be as in Proposition~\ref{prop:propagation}, so that
\(A_0(Y_h(B))\ne0\). The class \(\beta=b_0z_T-S\in A_0(Y_h(B_{k(X)}))\)
is nonzero and has zero transfer to \(k(U)\).
\end{lemma}

\begin{proof}
Among all partitions, each \(h\)-subset occurs as a block equally
often. There are \(pd\) blocks counted with multiplicity and \(pb_0\)
subsets, so the multiplicity is \(d/b_0\). Hence the transfer of \(z_T\)
to \(k(U)\) is \(d/b_0\) times the spectral cycle of the universal
element. This is an equality of cycles over \(k(U)\), since geometric
coefficients determine the coefficients on the Galois orbits. Thus
\(b_0z_T\) transfers to
\(dS\), as does \(S\).

For the nonvanishing, we first find a subfield of degree \(p\), over an
extension of \(k\), for which the difference is nonzero. There is a
closed point \(P\) of \(Y_h(B)\) with separable residue field and
\[
 b_0[P]-\frac{\deg P}{p}S\ne0,
\]
where \(p\mid\deg P\) by Proposition~\ref{prop:degree}. Otherwise
\(b_0\) would kill the degree kernel, since the classes \(z_E\) of
separable point fields \(E\) generate \(\CH_0(Y_h(B))\) by
Proposition~\ref{prop:completion}. But the kernel is nonzero, and
\(b_0\) is invertible on it by Proposition~\ref{prop:transfer}.

Let \(k'/k\) be the fixed field of a Sylow \(p\)-subgroup for the
normal closure of the residue field of \(P\). Its degree is prime to
\(p\), so \(B_{k'}\) stays division and restriction is injective on
the degree kernel. By additivity some point \(P'\) in the pullback of
\(P\) has nonzero difference over \(k'\). Its residue field \(R\) lies
in a Galois \(p\)-extension of \(k'\). In a tower of cyclic steps of
degree \(p\) from \(k'\) to \(R\), let \(T'/F'\) be the first step
where the index drops. Then \(B_{F'}\) is division and
\(\ind B_{T'}=h\), so \(T'\) embeds in \(B_{F'}\). Since
\(z_{R/F'}=[R:T']z_{T'/F'}\) and restriction followed by transfer from
\(F'\) to \(k'\) is multiplication by \([F':k']\), one has
\[
 b_0[P']-\frac{[R:k']}{p}S
   =[R:T']\cor_{F'/k'}(b_0z_{T'}-S),
\]
and consequently \(b_0z_{T'}-S\ne0\) over \(F'\).

The primitive geometric idempotents of \(T'\) decompose the split
\(ph\)-space into \(p\) summands of dimension \(h\). Let \(y\) range
over the elements of \(C_{B_{F'}}(T')\) with distinct eigenvalues in
\(B_{F'}\), and \(g\) over the units of \(B_{F'}\). The element
\(gyg^{-1}\), marked by the translates of the summands, defines a
point of \(X_{F'}\). This map from an open subset of affine space is
dominant: after splitting, the centralizer consists of all
block-diagonal endomorphisms, and conjugation reaches every decomposition of the
prescribed dimensions.

Over the function field of this parameter space the scheme of blocks
is the base change of \(\Spec T'\). So \(\beta\) pulls back to the
extension of \(b_0z_{T'}-S\). It is nonzero because Chow groups embed
under purely transcendental extensions: a rational equivalence over a
rational function field spreads to an open subset of affine space and
specializes at a rational point. Hence \(\beta\ne0\).
\end{proof}

\subsection{Raising the degree}

\begin{proof}[Proof of Proposition~\ref{prop:propagation}]
Recall that \(q=n-m-1\) and \(G=(C_p)^q\), and put \(s=p^q\).
Let \(E=k(X^{2s})\), with factors indexed by \((i,g)\) for \(i=1,2\)
and \(g\in G\). Let \(G\) permute the factors by translation on the
second index, and put \(F=E^G\). The action is faithful since \(X\)
has positive dimension, so \(E/F\) is Galois with group \(G\).

The field \(E\) has degree \(d^{2s}\), prime to \(p\), over the purely
transcendental extension \(k(U^{2s})\) of \(k\). Hence \(B_E\) is
division of period \(e\). Let \(T_{i,g}\subset B_E\) and
\(\beta_{i,g}=b_0z_{T_{i,g}}-S\) be the subfield and the class of
Lemma~\ref{lem:marked-class} pulled back from the indicated factor.
Each \(\beta_{i,g}\) is nonzero: over the corresponding copy of
\(k(X)\), the field \(E\) has degree \(d^{2s-1}\), prime to \(p\),
over a purely transcendental extension.

For a fixed pair \((i,g)\), replacing the factor \(X\) with this index
by \(U\) gives a subfield \(E'\subset E\). This forgets the partition
but retains the
element of \(B\). The extension \(E/E'\) has degree \(d\). On
\(A_0(Y_h(B_E))\) put
\[
 \Pi_{i,g}=d-\res_{E/E'}\cor_{E/E'}.
\]
By flat base change from \(X\to U\), the transfer of \(\beta_{i,g}\)
to \(E'\) is zero. All the other classes come from \(E'\) by
restriction. Hence \(\Pi_{i,g}\) multiplies \(\beta_{i,g}\) by \(d\)
and kills all the others. These identities and the nonvanishing
persist on adjoining independent variables.

\medskip
\noindent\textit{The algebra.}
Adjoin independent variables \(t_1,\ldots,t_q\) and put
\[
 K=F(t_1,\ldots,t_q),\qquad L=E(t_1,\ldots,t_q).
\]
Let \(\sigma_j\) generate the \(j\)-th factor of \(G\), and let
\(E_j\) be the subfield of \(E\) fixed by the kernel of the \(j\)-th
projection, cyclic of degree \(p\) over \(F\). Set
\[
 D=B_K\otimes_K
      \bigotimes_{j=1}^q(E_jK/K,\sigma_j,t_j),
\]
where the cyclic generator \(y_j\) satisfies \(y_j^p=t_j\) and
\(y_jc=\sigma_j(c)y_j\) for \(c\in E_jK\).

To see that \(D\) is division, consider the skew Laurent ring over
\(B_E\) with commuting units \(y_j\) acting on \(E\) by \(\sigma_j\)
and trivially on \(B\). In lexicographic order the least term of a
product is the product of the least terms, and its coefficient is
nonzero because \(B_E\) is division. So the ring is a domain. The
powers \(t_j=y_j^p\) are central. Localizing at the nonzero Laurent
polynomials in them over \(F\) gives a domain over \(K\) of dimension
\(s[L:K](ph)^2=(phs)^2\), since the exponents of the \(y_j\) modulo
\(p\) give a basis over \(B_L\) of size \(s\). The fields \(E_j\) have
tensor product \(E\) over \(F\), so the cyclic presentations give a
surjection from \(D\) onto this domain. The dimensions agree, and
\(D\) is a division algebra of degree \(phs=p^n\).

Since \(B\) is division of degree \(ph\), its period \(e\) is
divisible by \(p\). Each cyclic factor is killed by \(p\) in the
Brauer group, so the period of \(D\) divides \(e\). Over \(L\) the
cyclic factors split and \(B_L\) has period \(e\). Hence \(D\) has
period \(e\).

\medskip
\noindent\textit{The two subfields.}
The field \(L\) embeds in \(D\) through the factors \(E_jK\), with
\([L:K]=s\) and centralizer \(B_L\). Let
\(T_i\subset B_L\subset D\) be the field generated by \(L\) and
\(T_{i,1}\), where \(1\in G\) is the identity. It has degree \(p\) over \(L\) because \(B_L\) is
division, so \([T_i:K]=ps=p^{n-m}\). Over \(L\) the algebras \(D_L\)
and \(B_L\) are Brauer-equivalent. Let
\[
 \theta\colon\CH_0(Y_h(B_L))\longrightarrow\CH_0(Y_h(D_L))
\]
be the isomorphism of Lemma~\ref{lem:comparison}. It commutes with
\(G=\Gal(L/K)\) and matches the classes of point fields. Therefore
\[
 b_0(z_{T_1}-z_{T_2})
   =\cor_{L/K}\theta(\beta_{1,1}-\beta_{2,1}),
\]
since the spectral classes cancel. Restriction of a Galois transfer is
the sum of the conjugates, so
\[
 \theta^{-1}\res_{L/K}\bigl(b_0(z_{T_1}-z_{T_2})\bigr)
   =\sum_{g\in G}(\beta_{1,g}-\beta_{2,g}).
\]
Applying \(\Pi_{1,1}\), with the \(t_j\) adjoined, gives
\(d\beta_{1,1}\). This is nonzero, because \(p\) kills
\(\beta_{1,1}\ne0\) and \(p\nmid d\). Hence \(z_{T_1}\ne z_{T_2}\).

Finally, \(E\) is finitely generated over \(k\) and finite over \(F\).
So \(F\) and \(K\) are finitely generated over \(k\).
\end{proof}

\subsection{Torsion and inequivalent subfields}

\begin{proof}[Proof of Theorem~\ref{thm:torsion}\textup{(ii)} and
Corollary~\ref{cor:subfields}\textup{(ii)}]
Let \(m\ge2\), and recall that \(\operatorname{char}k_0\ne p\). Choose a finite
extension \(k_1\) of \(k_0\) that contains a primitive \(p\)-th root of
unity, and \(\sqrt{-1}\) if \(p=2\), and put \(k_0'=k_1(t)\), an infinite
field. Let
\(C\) be the algebra of degree \(h\) over \(k\) given by
Proposition~\ref{prop:odd} for odd \(p\) and by
Proposition~\ref{prop:two} for \(p=2\). Then
\[
 C_{k(a,b)}\otimes_{k(a,b)}(a,b)_p
\]
is a division algebra of degree \(ph\) with a nonzero degree kernel on
its variety of ideals of reduced dimension \(h\). Its period is \(p\),
except for \(p=m=2\), when it is four. In all cases \(k(a,b)\) is
finitely generated over \(k_0\). Take this algebra for \(B\) in
Proposition~\ref{prop:propagation}. The result is a division algebra
\(D\) of degree \(p^n\) and the same period, over a finitely generated
extension of \(k_0\), with two subfields \(T_1,T_2\) of degree
\(p^{n-m}\) whose classes differ. The nonzero class
\(z_{T_1}-z_{T_2}\) has degree zero, so it is torsion. By
Theorem~\ref{thm:stable} the subfields are not stably R-equivalent,
and in particular they are not R-equivalent.
\end{proof}
\section{Subfields of half the degree}\label{sec:half}

In this section the characteristic of \(F\) is not \(2\). Then every
subfield of \(2\)-power degree is separable over \(F\). For \(p=2\) and
\(m=1\) all subfields of degree \(2^{n-1}\) in a
division algebra of degree \(2^n\) are stably R-equivalent, by
Corollary~\ref{cor:subfields}(i). Theorem~\ref{thm:half} removes the
common blocks in two cases. In degree four this is known, by the proof
of \cite[Theorem~6.6]{Kr}. We give a formula for a link. It is a line
if generators \(u,v\) of the two subfields with \(u^2,v^2\in F\) satisfy
\(uv+vu\in F\). Otherwise the square of an element of a suitable
quaternion algebra gives a quadratic form over \(F\) for which \(u,v\)
are isotropic vectors, and a conic of isotropic vectors joins them.

\begin{proof}[Proof of Theorem~\ref{thm:half}\textup{(i)}]
Write the two subfields as \(F[u]\) and \(F[v]\) with \(u,v\notin F\)
and \(u^2=\alpha\), \(v^2=\beta\) in \(F^\times\). Suppose that
\(x\in A\otimes_FF[t]\) satisfies
\[
 x^2\in F[t],\qquad x(0)\in F^\times u,\qquad x(1)\in F^\times v .
\]
The span of \(1\) and \(x\) is then an étale subalgebra of dimension
two on the open of the line where \(x^2\) is invertible and \(1,x\)
are independent. This open contains \(0\) and \(1\). The reduced ranks
of the geometric idempotents are locally constant, and both equal two at
\(0\). So the two subfields are joined by an R-link, and it suffices
to find \(x\).

Put \(w=uv+vu\), which commutes with \(u\) and \(v\). If \(w\in F\),
take \(x=(1-t)u+tv\). Its square is
\((1-t)^2\alpha+t^2\beta+t(1-t)w\).

Suppose \(w\notin F\). The field \(M=F[w]\) has degree two or four
over \(F\). In the second case it is its own centralizer and contains
\(u\) and \(v\). Then \(w=2uv\) and \(w^2=4\alpha\beta\in F\), which is
absurd. So \(M\) is quadratic. Write \(M=F\oplus Fw_0\) with
\(w-w_0\in F\) and \(w_0^2\in F\), and let \(\pi\colon M\to F\) be the
linear form with \(\pi(1)=0\) and \(\pi(w_0)=1\). Then \(\pi(w)=1\).

The centralizer \(C=C_A(M)\) is a quaternion algebra over \(M\)
containing \(u\) and \(v\). If \(u\in M\) then \(M=F[u]\), so \(v\)
commutes with \(u\) and \(v=(2u)^{-1}w\in M\). An element of
\(F[u]\setminus F\) with square in \(F\) lies in \(Fu\), so \(v\in Fu\)
and \(w\in F\), a contradiction. Hence \(u\notin M\), and similarly
\(v\notin M\). Since \(u^2,v^2\in M\), both lie in the space \(C^0\)
of quaternions of reduced trace zero, of dimension three over \(M\)
and six over \(F\). For \(z,z'\in C^0\) the elements \(z^2\) and
\(zz'+z'z\) lie in \(M\). Consider on \(C^0\) the quadratic form
\(\pi(z^2)\) over \(F\), with polar form
\[
 \langle z,z'\rangle=\pi(zz'+z'z).
\]
It is nondegenerate: for \(z\ne0\) the square \(z^2\) is a nonzero
element of \(M\), so \(\langle z,\mu z\rangle=\pi(2\mu z^2)\) is
nonzero for some \(\mu\in M\). Moreover \(\pi(u^2)=\pi(v^2)=0\) and
\(\langle u,v\rangle=1\), so \(u,v\) span a hyperbolic plane. Its
orthogonal complement is nondegenerate of dimension four, and contains
\(y\) with \(\epsilon=\pi(y^2)\ne0\). Put
\[
 x=-\epsilon(1-t)^2u+t^2v+t(1-t)y .
\]
Then \(x^2\in M\otimes_FF[t]\) and
\[
 \pi(x^2)=-\epsilon(1-t)^2t^2+t^2(1-t)^2\epsilon=0,
\]
so \(x^2\in F[t]\). Also \(x(0)=-\epsilon u\) and \(x(1)=v\).
\end{proof}

For part (ii) we pass to centralizers of quadratic subfields.
R-equivalence there implies R-equivalence in \(D\).

\begin{lemma}\label{lem:centralizer}
Let \(D\) be a central division algebra of degree \(2^n\) over \(F\),
\(n\ge3\), and let \(\Lambda\subset D\) be a quadratic subfield. If
two subfields of \(C_D(\Lambda)\) of degree \(2^{n-2}\) over
\(\Lambda\) are R-equivalent over \(\Lambda\), then they are
R-equivalent in \(D\) over \(F\).
\end{lemma}

\begin{proof}
All members of a chain of R-links in \(C=C_D(\Lambda)\) are fields,
since \(C\) is division. So it suffices to treat one R-link. If its marks
coincide there is nothing to prove. Otherwise a coordinate change over
\(\Lambda\) places the marks at \(0\) and \(1\). Let
\(U\subset\mathbb A^1_F\) be the complement of the images of the
excluded parameters under \(\mathbb A^1_\Lambda\to\mathbb A^1_F\). It
contains \(0\) and \(1\). The restriction of the family to
\(U_\Lambda\) is a finite étale algebra over \(U_\Lambda\), hence over
\(U\). It is a subbundle of
\(C\otimes_\Lambda\mathcal O_{U_\Lambda}=C\otimes_F\mathcal O_U\),
hence of \(D\otimes_F\mathcal O_U\). Its fibers at \(0\) and \(1\) are
the given fields. They have degree \(2^{n-1}\) over \(F\), so their
geometric idempotents have reduced rank two in \(D\). The ranks are
constant on the connected base \(U\), so the family is an R-link in
\(D\) over \(F\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:half}\textup{(ii)}]
Finite separable extensions of \(F\) are again \(2\)-special and admit towers of quadratic steps. Such a tower in a maximal
subfield of \(D\) contains a subfield of degree \(2^{n-1}\). An
admissible subalgebra is a subfield of this degree, since \(D\) is
division. We prove by induction on \(n\), for all such fields \(F\),
that any two of them, \(T\) and \(T'\), are R-equivalent. For \(n=2\)
this is part (i).

Let \(n\ge3\). Choose quadratic subfields \(L\subset T\) and
\(L'\subset T'\). By Lemma~\ref{lem:common-quadratic}, with
\(e=2^{n-1}\), there are \(g\in D^\times\) and a quadratic subfield
\(N\) that commutes with \(L\) and \(L''=gL'g^{-1}\) and differs from
both. Put \(T''=gT'g^{-1}\). The fields \(LN\) and \(NL''\) have
degree four. Extending each to a maximal subfield and taking a tower
of quadratic steps gives subfields
\[
 M_1\supset LN,\qquad M_2\supset NL'',\qquad
 [M_1:F]=[M_2:F]=2^{n-1}.
\]
Now \(T\) and \(M_1\) contain \(L\), \(M_1\) and \(M_2\) contain
\(N\), and \(M_2\) and \(T''\) contain \(L''\). For each of these
pairs let \(\Lambda\) be the common quadratic subfield. Both fields
lie in \(C_D(\Lambda)\), a division algebra of degree \(2^{n-1}\) over
\(\Lambda\), and have degree \(2^{n-2}\) over \(\Lambda\). By
induction they are R-equivalent over \(\Lambda\), and by
Lemma~\ref{lem:centralizer} they are R-equivalent in \(D\). Thus
\(T\sim_RT''\). Finally \(T''\sim_RT'\), by interpolating between
\(g\) and \(1\) in the units of \(D\).
\end{proof}

\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\let\MakeUppercase\relax
\makeatletter\let\@mkboth\@gobbletwo\makeatother

\endgroup
\markright{References}
\end{document}